\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=27.5mm,vmargin=30.5mm,headheight=14pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,64,94}
\usepackage[unicode,pdfencoding=auto,psdextra,colorlinks=true,
  linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\hypersetup{pdftitle={Spectral measures and the density of states of the period-doubling Hamiltonian},
 pdfsubject={Local dimension of the spectrum, trace orbits and spectral measures},
 pdfkeywords={period doubling, spectral measures, subordinacy, Hausdorff dimension}}
\usepackage[open,openlevel=2]{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{consequence}[lemma]{Corollary}
\newcommand{\ProofPoint}[2]{\phantomsection\label{pf:#1}\ResultBookmark{3}{Proof of #2}}
\newcommand{\ProofRef}[2]{\hyperref[pf:#1]{#2, p.~\pageref*{pf:#1}}}
\newcommand{\ThmLink}[1]{\ResultBookmark{2}{Theorem \thetheorem. #1}}
\makeatletter
\newcommand{\ResultBookmark}[2]{\bookmark[level=#1,dest=\@currentHref]{#2}}
\makeatother
\theoremstyle{definition}

\numberwithin{equation}{section}
\renewcommand{\theequation}{\ifcase\value{section}\else\thesection.\fi\arabic{equation}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\arsinh}{arsinh}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ran}{ran}
\newcommand{\Om}{\Omega_{\mathrm{PD}}}
\newcommand{\Dimo}{\dim_{\mathrm H}}
\newcommand{\Dimp}{\dim_{\mathrm P}}
\newcommand{\id}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\vv}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\mx}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\rr}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cT}{\mathcal T}
\newcommand{\dd}{\,d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\title[Spectral measures of the period-doubling Hamiltonian]{Spectral measures and the density of states\\
of the period-doubling Hamiltonian}
\date{}
\begin{document}
\begin{abstract}
For the period-doubling Hamiltonian at every nonzero coupling,
the odd and even spectral measures at a reflection center have
the same support and exact dimensions one and zero, respectively.
The odd measure gives full mass to bounded trace orbits, which
therefore have Hausdorff dimension one locally throughout the spectrum.
We obtain sharp logarithmic bounds for the even measure and
compute the escape projections for all phases.
The density of states gives full mass to unbounded orbits that
approach $(-1,-1)$ along both parities. Almost every phase has maximal
spectral type singular to the density of states. For Baire generic
phases all spectral measures share a carrier of Hausdorff dimension zero
and have lower and upper local dimensions zero and one almost everywhere.
\end{abstract}
\maketitle
\section*{Introduction}
The period-doubling spectrum $\Sigma$ is a Cantor set of Lebesgue
measure zero \cite{BBG}. Both the bounded and the unbounded trace
orbits form dense uncountable subsets of $\Sigma$ \cite{LQY}.
Which energies carry spectral mass? We compare the odd and even
measures at a reflection center with the density of states. We then
ask what can be said at an arbitrary phase and how the answer
depends on the meaning of a typical phase.

\subsection*{The operator and its spectrum}
Let $\zeta(a)=ab$, $\zeta(b)=aa$, $W_n=\zeta^n(a)$,
$\widetilde W_n=\zeta^n(b)$ and $N_n=2^n$. The words $W_n$ are nested
prefixes of the fixed point $x=x_1x_2\cdots=\lim_n W_n=abaaabab\cdots$.
Following S\"ut\H{o} \cite[\S\S2 and 6.1]{Suto}, we take the phase space
\[
 \Om=\{\xi\in\{a,b\}^{\Z}:\xi_p\cdots\xi_q\text{ occurs in }x
               \text{ for all }p\le q\},\qquad (S\xi)_j=\xi_{j+1}.
\]
Fix $\lambda\in\R\setminus\{0\}$ throughout. With $g(a)=1$ and $g(b)=-1$,
define $H_\xi$ on $\ell^2(\Z)$ by
\begin{equation}\label{e:H}
 (H_\xi u)(j)=u(j+1)+u(j-1)+V_\xi(j)u(j),\qquad V_\xi(j)=\lambda g(\xi_j).
\end{equation}
Primitivity gives minimality and a unique invariant probability $\rho$
on the hull with its product topology \cite{Que}. All phases share a
spectrum $\Sigma$, since every finite word occurs in every phase and
one can translate finitely supported approximate eigenvectors.

\subsection*{Two centered phases and their measures}
For $j\ge1$ let $v_2(j)=\max\{n:2^n\mid j\}$. The substitution gives
$x_{2j-1}=a$ and $x_{2j}$ equal to the letter other than $x_j$.
Thus $w(j):=\lambda g(x_j)=\lambda(-1)^{v_2(j)}$.
For $\tau\in\{\lambda,-\lambda\}$ let $H_\tau$ have potential
\begin{equation}\label{e:tau}
 V_\tau(0)=\tau,\qquad V_\tau(\pm j)=w(j)\quad(j\ge1).
\end{equation}
Both phases lie in $\Om$. Center $x$ at $2^n$ along the parity for
which $\ell_n:=(-1)^n\lambda=\tau$ and use $v_2(2^n\pm j)=v_2(j)$ for
$0<j<2^n$. Their shift orbits $\mathcal O_\tau$ exhaust the phases
with a reflection center (Lemma~\ref{l:holes}).

For any phase $\xi$ and Borel set $A$ write
\begin{equation}\label{e:meas}
 \mu_{\xi,f}(A)=\langle f,\id_A(H_\xi)f\rangle,\qquad
 m_\xi=\tfrac12(\mu_{\xi,\delta_0}+\mu_{\xi,\delta_1}).
\end{equation}
By \eqref{e:H}, $\delta_0,\delta_1$ are jointly cyclic, so $m_\xi$
represents the maximal spectral type. All phases have purely singular
continuous spectrum \cite{DPD}. A set \emph{carries} a measure if
its complement has measure zero.

Write $\mu_f^{(\tau)}$ for the spectral measure of $f$ under $H_\tau$.
Both operators preserve even and odd functions about zero. The odd
restrictions coincide since odd functions vanish at the center.
The common odd measure and the two even measures are
\begin{equation}\label{e:odd}
 \nu_D=\mu_{e_1^-}^{(\tau)},\qquad e_1^-=(\delta_1-\delta_{-1})/\sqrt2,
 \qquad \mu_\tau=\mu_{\delta_0}^{(\tau)}\quad(\tau=\pm\lambda).
\end{equation}
The two vectors are cyclic in their respective subspaces.

The density of states measure $\nu$ and the integrated density of states $N$ are given by
\begin{equation}\label{e:dos}
 \nu=\int_{\Om}\mu_{\xi,\delta_0}\dd\rho(\xi)
     =\int_{\Om}m_\xi\dd\rho(\xi),\qquad N(E)=\nu((-\infty,E]).
\end{equation}
The equality follows by shift invariance. The measure $\nu$ has no
atoms and $\supp\nu=\Sigma$, since $m_\xi$ has these properties for
every $\xi$.

\subsection*{Trace orbits and local dimensions}
Let $t_n(E)$ denote the trace of the transfer matrix for $W_n$. Section~\ref{s:blocks} gives
\begin{equation}\label{e:rec}
 t_0=E-\lambda,\qquad t_1=E^2-\lambda^2-2,\qquad
 t_{n+2}=t_{n+1}(t_n^2-2)-2\quad(n\ge0).
\end{equation}
Set $B=\{E\in\Sigma:\sup_n|t_n(E)|<\infty\}$ and
$E_\infty=\Sigma\setminus B$.

The unbounded orbits split into three disjoint sets
(Proposition~\ref{p:split}),
\begin{equation}\label{e:classes}
 \begin{aligned}
 E_\lambda&=\{E\in\Sigma:|t_{2k+1}(E)|\longrightarrow\infty\},\\
 E_{-\lambda}&=\{E\in\Sigma:|t_{2k}(E)|\longrightarrow\infty\},\\
 \rr&=\{E\in E_\infty:\liminf_n\max(|t_n(E)|,|t_{n+1}(E)|)\le2\}.
 \end{aligned}
\end{equation}

For $I_h(E)=(E-h,E+h)$ and a finite positive measure $\omega$, define
\[
 \underline d_\omega(E)=\liminf_{h\downarrow0}
 \frac{\log\omega(I_h(E))}{\log h},\qquad
 \overline d_\omega(E)=\limsup_{h\downarrow0}
 \frac{\log\omega(I_h(E))}{\log h}.
\]
Write $d_\omega(E)$ for their common value when it exists. A measure
is \emph{exact dimensional} of dimension $d$ if $d_\omega(E)=d$ for
$\omega$-almost every $E$. Write $\Dimp$ for packing dimension and
$N_*\omega(A)=\omega(N^{-1}(A))$ for the image under $N$.

\begin{theorem}[The odd spectral measure]\label{t:odd}
\ThmLink{The odd spectral measure}
The common odd measure $\nu_D$ is exact dimensional of dimension
one. Moreover,
\[
                   \nu_D(B)=1,\qquad \supp\nu_D=\Sigma .
\]
\end{theorem}

Thus $B$ has positive $\nu_D$-mass in every open interval meeting $\Sigma$.

\begin{corollary}[Full Hausdorff dimension]\label{c:full}
\ResultBookmark{2}{Corollary \thecorollary. Full Hausdorff dimension}
For every open interval $I$ meeting $\Sigma$,
\begin{equation}\label{e:fulldim}
             \Dimo(\Sigma\cap I)=\Dimo(B\cap I)=1 .
\end{equation}
In particular $\Dimo\Sigma=\Dimo B=1$.
\end{corollary}

\begin{theorem}[The even spectral measures]\label{t:even}
\ThmLink{The even spectral measures}
For $\tau=\pm\lambda$, the center measure $\mu_\tau$ is exact
dimensional of dimension zero, with
\[
 \supp\mu_\tau=\Sigma,\qquad \mu_\tau(E_\tau)=1,\qquad
                   \Dimo E_\tau=\Dimp E_\tau=0 .
\]
For every $E\in E_\tau$, as $h\downarrow0$,
\begin{equation}\label{e:log}
 \mu_\tau(I_h(E))\asymp_E\frac1{\log(1/h)},\qquad
 \nu(I_h(E))\asymp_E\frac1{\log^2(1/h)} .
\end{equation}
In the integrated density of states coordinate, $N_*\mu_\tau$ is
exact dimensional of dimension $1/2$.
\end{theorem}

\clearpage
The constants in \eqref{e:log} may depend on $E$ and $\lambda$.
The second estimate concerns a $\nu$-null set. The next theorem
identifies a common carrier for the density of states and the
spectral measures of almost every phase.

Let $\rr_{\mathrm s}$ be the set of $E\in\rr$ for which
both $(|t_{2k}|)_k$ and $(|t_{2k+1}|)_k$ are unbounded and
\begin{equation}\label{e:slow}
        \log(2+|t_n|)\le n(\log n)^2\quad\text{for all sufficiently large }n.
\end{equation}

\begin{theorem}[The density of states]\label{t:dos}
\ThmLink{The density of states}
For every $\lambda\ne0$,
\begin{equation}\label{e:doszero}
                 \nu(B)=0,\qquad \nu(\rr_{\mathrm s})=1 .
\end{equation}
There exists a Borel set $A\subset\rr_{\mathrm s}$ with $\nu(A)=1$
such that, for $\rho$-almost every phase $\xi$,
\[
 \id_A(H_\xi)=\id_{\rr_{\mathrm s}}(H_\xi)=I,\qquad
                            \id_B(H_\xi)=0 .
\]
Every $E\in A$ satisfies, for $i=0,1$,
\[
 \liminf_{k\to\infty}\max\{|t_{2k+i}(E)+1|,\ |t_{2k+i+1}(E)+1|\}=0 .
\]
\end{theorem}
Thus $\nu_D,\mu_\lambda,\mu_{-\lambda}$ and $\nu$ are pairwise
mutually singular. The full-measure set of phases in Theorem~\ref{t:dos}
works for all vectors simultaneously.

\subsection*{Individual phases}
For the escape sets we can identify every phase with nonzero projection.
Let $(R_pf)(j)=f(2p-j)$ denote reflection about $p\in\Z$.

\begin{theorem}[Spectral projections for every phase]\label{t:phase}
\ThmLink{Spectral projections for every phase}
Fix $\tau=\pm\lambda$.
\begin{enumerate}
\item[\textup{(i)}] Suppose $V_\xi=V_\tau(\cdot-p)$ for some $p\in\Z$.
For $f\in\ell^2(\Z)$ put $f_\pm=(f\pm R_pf)/2$. Then
\begin{equation}\label{e:mass}
 \mu_{\xi,f}(B)=\|f_-\|^2,\qquad
 \mu_{\xi,f}(E_\tau)=\|f_+\|^2,\qquad
 \mu_{\xi,f}(E_{-\tau}\cup\rr)=0.
\end{equation}
\item[\textup{(ii)}] For every $\xi\in\Om$,
\begin{equation}\label{e:projection}
 \id_{E_\tau}(H_\xi)=
 \begin{cases}
 (I+R_p)/2,& V_\xi=V_\tau(\cdot-p)\ \text{for some }p\in\Z,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular, if $\xi$ has no reflection center, $B\cup\rr$ carries
every spectral measure of $H_\xi$.
\end{enumerate}
\end{theorem}

\subsection*{Two notions of a typical phase}
For $\rho$-almost every phase, Theorem~\ref{t:dos} gives the same
carrier as for $\nu$. Nevertheless, almost every pair of phases has mutually singular
maximal spectral types. For a dense $G_\delta$ set of phases we find
a common carrier in a different part of $\rr$.

For $n\ge1$ let $a_n=2^{n/2}/n$ and set
\begin{equation}\label{e:fast}
 U_n=\{E\in\Sigma: |t_n^2-2|<e^{-a_n},\quad |t_{n+1}|>e^{a_n}\}.
\end{equation}
Write $\rr_{\mathrm f}$ for the energies in $\rr$ for which
$\{k\ge1:E\in U_{2k+i}\}$ has upper natural density one for each
$i=0,1$. The two upper limits may occur along different subsequences.
By \eqref{e:slow}, $\rr_{\mathrm f}\cap\rr_{\mathrm s}=\varnothing$.

\begin{theorem}[Almost sure and Baire generic phases]\label{t:typ}
\ThmLink{Almost sure and Baire generic phases}
Fix a finite positive Borel measure $\sigma$ on $\R$.
\begin{enumerate}
\item[\textup{(i)}] For $\rho$-almost every $\xi$, $m_\xi\perp\sigma$.
In particular, $m_\xi\perp\nu$ almost surely, and $m_\xi\perp m_{\xi'}$
for $(\rho\times\rho)$-almost every pair $(\xi,\xi')$.
\item[\textup{(ii)}] There are a dense $G_\delta$ set $\mathcal G\subset\Om$
with $\rho(\mathcal G)=0$ and a single Borel set $F\subset\rr_{\mathrm f}$
such that
\[
 \Dimo F=0,\qquad \sigma(F)=\nu(F)=0,\qquad
 \id_F(H_\xi)=I\quad\text{for all }\xi\in\mathcal G.
\]
For every $\xi\in\mathcal G$ and every nonzero spectral measure
$\omega$ of $H_\xi$,
\[
 \underline d_\omega(E)=0,\qquad \overline d_\omega(E)=1
       \quad\text{for }\omega\text{-almost every }E.
\]
\end{enumerate}
\end{theorem}

Both the exceptional set in (i) and the sets $\mathcal G,F$ in (ii)
may depend on $\sigma$. The results leave two questions open. What is $m_\xi(B)$ at
a prescribed phase without a center? What is the local dimension
of $\nu$ at $\nu$-typical energies?

\subsection*{Related work}
Bellissard, Bovier and Ghez \cite{BBG} studied the spectrum, gap labels
and opening of gaps at weak coupling. Damanik \cite{DPD} proved
absence of eigenvalues throughout the hull. Liu, Qu and Yao
\cite[Theorems~1.1, 1.3 and 1.8]{LQY} coded the spectrum and determined
its gap structure. They proved the lower bound
$\Dimo\Sigma\ge\log((1+\sqrt5)/2)/\log4$.
Corollary~\ref{c:full} obtains equality with the ambient dimension
already on $B$. Theorem~\ref{t:dos} shows why a result about the
size of $B$ alone cannot locate the density of states.

Baz\~ao, Carvalho and de Oliveira \cite[Theorem~1.1(i)]{BCO}
state a positive lower bound for the lower Hausdorff dimension of
the spectral measure of every nonzero vector. The center vector
gives a counterexample to this assertion. In the indexing of
\cite[Eq.~(1.1)]{BCO}, the two-sided word $W_{2n}\mid W_{2n}$ in the
limit has center $-1$ with letter $a$. Indeed the last letter on the
left is $a$, and $v_2(2^{2n}-j)=v_2(j)$ for $0<j<2^{2n}$. Any two
distinct real site values reduce to our normalization by subtracting
their mean. Hence the spectral measure at $\delta_{-1}$ there is a
translate of $\mu_\lambda$. Theorem~\ref{t:even}
gives it a carrier of packing dimension zero. This also rules out
including that particular phase in the generic set of
\cite[Theorem~1.1(ii)]{BCO}. The proof of \cite[Proposition~2.1]{BCO}
uses the uniform trace bound quoted in \cite[Theorem~3.3]{BCO}
from \cite{Car}. See \cite[Remark~1.4]{LQY} and the corrigendum
\cite{Corr}. The upper local dimension one in
Theorem~\ref{t:typ}(ii) holds on a residual set disjoint from
both exceptional orbits.

\subsection*{Organization of the proofs}
The two substitution blocks of length $2^n$ agree on a palindrome of
length $2^n-1$. Reflection in this palindrome preserves a truncated
solution norm. Related uses of reflection in spectral theory appear
in \cite{HKS,DGR}. This identity and the trace recursion underlie
the proofs below.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cp{.60\linewidth}l@{}}
\toprule
Section & Step in the argument & Result \\
\midrule
\ref{s:blocks} & Classify trace orbits and code their signs. & \begin{tabular}[t]{@{}l@{}}Proposition~\ref{p:split}\\Lemma~\ref{l:code}\end{tabular} \\
\ref{s:sub} & Use reflection and subordinacy to locate the two cyclic measures on the spectrum. & Formula \eqref{e:cyclic} \\
\ref{s:odd} & Pass from the arcsine law to transfer estimates and then to full dimension. &
\begin{tabular}[t]{@{}l@{}}\ProofRef{odd}{Theorem 1}\\\ProofRef{full}{Corollary 1}\end{tabular} \\
\ref{s:log} & Subdivide a block into four to estimate the even measure in both coordinates. &
\ProofRef{even}{Theorem 2}\\
\ref{s:dos} & Reduce boundedness on one parity to the decay of the trace product. &
\hyperref[p:oneparity]{Proposition~\ref*{p:oneparity}}\\
\ref{s:zero} & Exclude this decay almost surely and pass from the average to the phases. &
\ProofRef{dos}{Theorem 3}\\
\ref{s:proj} & Compute the escape projections with and without a reflection center. &
\ProofRef{phase}{Theorem 4}\\
\ref{s:typ} & Compare almost sure and Baire generic phases by two translation arguments. &
\ProofRef{typ}{Theorem 5}\\
\bottomrule
\end{tabular*}
\end{center}
Theorem~\ref{t:dos} uses the sign law from Section~\ref{s:blocks}
and is independent of the dimension proofs.
Theorem~\ref{t:phase} uses \eqref{e:cyclic} and the four-block
identity from Section~\ref{s:log}. Its centered projections,
together with the local estimate of Lemma~\ref{l:nearone},
enter the proof of Theorem~\ref{t:typ}(ii).

\smallskip
The numbering in citations to \cite{BCO,LQY,Suto} follows the
preprint versions listed below.
\clearpage

\section{Substitution blocks and trace orbits}\label{s:blocks}
The two level-$n$ blocks differ only at their last letter.
We first locate these sites in any phase.

\subsection{Block boundaries and reflection centers}
\begin{lemma}[The nested residue classes]\label{l:holes}
Every phase has a unique sequence of nested residue classes
\begin{equation}\label{e:holes}
 C_0=\Z,\qquad C_n=c_n+N_n\Z,\qquad C_{n+1}\subset C_n,\qquad
 V_\xi(j)=\ell_n\quad(j\in C_n\setminus C_{n+1}).
\end{equation}
The intersection of the $C_n$ is empty or a singleton. In the latter
case, if the point is $p$, then $V_\xi(j)=V_\tau(j-p)$ with
$\tau=V_\xi(p)$. These are precisely the phases invariant under some
reflection $j\mapsto h-j$, $h\in\Z$. Under $\rho$, $c_n$ is uniform
modulo $N_n$.
\end{lemma}
\begin{proof}
Realize larger and larger windows of $\xi$ as translates of
factors of $x$. Pass to a diagonal subsequence on which the
translates of $2^n\Z$ stabilize modulo $2^n$ for every $n$.
The formula for $w$ gives \eqref{e:holes}. Given $C_n$, all
its sites of value $-\ell_n$ lie in $C_{n+1}$, and they include
$C_{n+1}\setminus C_{n+2}$. Any one of them determines $C_{n+1}$.
This also gives measurability by searching a fixed enumeration of
$\Z$. Uniformity follows by shift invariance.

If $p$ belongs to every $C_n$, no other integer does, and each
$j\ne p$ has value $\ell_{v_2(j-p)}$. Conversely, invariance
under $j\mapsto h-j$ gives $2c_n\equiv h\bmod 2^n$ by uniqueness.
Hence $h$ is even and $h/2\in C_n$ by the congruence at level $n+1$.
\end{proof}

For $s\in C_n$ the sites $s+1,\ldots,s+N_n-1$ therefore have
values $w(1),\ldots,w(N_n-1)$. This word is palindromic, because
$v_2(N_n-j)=v_2(j)$ for $0<j<N_n$. The endpoint $s+N_n$ has value
$\ell_n$ or $-\ell_n$. The two possible words on $(s,s+N_n]$ are
$W_n,\widetilde W_n$, as follows also by induction from
$W_{n+1}=W_n\widetilde W_n$ and $\widetilde W_{n+1}=W_n W_n$.

\subsection{Trace identities and finite spectra}\label{s:interlace}
On the fixed right half-line set
\[
 T_j=\mx{E-w(j)}{-1}10,\quad P_0=I,\quad P_j=T_j\cdots T_1,\quad
 A_n=P_{N_n},\quad \gamma_n=(A_n)_{21}.
\]
All these matrices have determinant one. Write $U_{12}$ for the
matrix with a single $1$ at $(1,2)$ and $S_n=I+2\ell_n U_{12}$.
The transfer matrix of $\widetilde W_n$ is $S_n A_n$. The
Cayley--Hamilton identity gives
\begin{equation}\label{e:matrix}
 A_{n+1}=S_n A_n^2=S_n(t_n A_n-I),\qquad
 \gamma_{n+1}=t_n\gamma_n,\qquad \gamma_0=1 .
\end{equation}
Taking traces and using $\ell_{n+1}=-\ell_n$ yields
\begin{equation}\label{e:prod}
 t_{n+1}=t_n^2-2+2\ell_n\gamma_{n+1},\qquad
 2\ell_n\gamma_n=t_{n-1}^2-2-t_n\ (n\ge1),\qquad
 \gamma_n=\prod_{j<n}t_j .
\end{equation}
Eliminating $\gamma_n$ gives \eqref{e:rec}. If $t_k=0$, then
$t_{k+1}=-2$ and $t_j=2$ for $j\ge k+2$. In this case the two
level-$(k+1)$ matrices are $-S_k$ and $-I$ and preserve the line
of $e_1=(1,0)^\T$, acting by $-1$. The solution starting with
$(u(1),u(0))^\T=e_1$ is bounded and has modulus one just after
each block boundary. Cutting it off after successively more blocks
gives vectors of diverging norm and bounded residual, so $E\in\Sigma$.
Thus every trace zero belongs to $B$.

We derive the spectral covering and the trace-zero coordinates
of \cite[Lemmas~2.2 and 7.1]{LQY} from a single interlacing argument.
Let $J^{(n)}$ be the Dirichlet matrix on the first $N_n-1$ sites
of $w$, $n\ge1$. Expansion of the determinant gives the solution
recurrence, hence $\det(E-J^{(n)})=\gamma_n(E)$. Its eigenvalues
$\lambda_{n,j}$, $1\le j<N_n$, are simple and ordered increasingly.
Deleting the midpoint of $J^{(n+1)}$ leaves two copies of $J^{(n)}$.
Each $\lambda_{n,j}$ occupies positions $2j-1$ and $2j$ in this
minor. Interlacing forces $\lambda_{n+1,2j}=\lambda_{n,j}$.

The eigenvalue counting measures normalized by $N_n$ converge
weakly to $\nu$. Indeed for a polynomial $P$,
$N_n^{-1}\tr P(J^{(n)})$ differs by $O_P(N_n^{-1})$ from the spatial
average of $\langle\delta_j,P(H_\tau)\delta_j\rangle$ on these sites,
since only sites within $\deg P$ of an endpoint are affected.
Unique ergodicity and \eqref{e:dos} give the limit, and the spectra
are uniformly bounded. Now $\lambda_{n,j}$ has index $2^m j$ at
level $n+m$. Continuity of $N$ therefore gives
\[
 N(\lambda_{n,j})=\lim_{m\to\infty}\frac{2^m j}{N_{n+m}}=\frac{j}{N_n}.
\]

In particular the trace zeros are dense in $\Sigma$ since their
union contains all these finite spectra and $\supp\nu=\Sigma$.
If $|t_n|,|t_{n+1}|>2$, the same strict bound holds at all later
indices by \eqref{e:rec}. On a neighborhood with these two strict
inequalities no trace can vanish, even at an earlier index. Hence
\begin{equation}\label{e:band}
 E\in\Sigma\quad\Longrightarrow\quad
         \min(|t_n(E)|,|t_{n+1}(E)|)\le2\qquad(n\ge0).
\end{equation}

\subsection{Escape and return}\label{s:split}
Put $r_\lambda=0$ and $r_{-\lambda}=1$. Thus $\ell_n=\tau$
exactly at $n=2k+r_\tau$. On $E_\tau$ it is the next trace that
escapes.
\begin{proposition}[Classification of trace orbits]\label{p:split}
The union $E_\infty=E_\lambda\sqcup E_{-\lambda}\sqcup\rr$ is disjoint.
For $E\in E_\tau$ and $n=2k+r_\tau$, there is $a_E>0$ such that
as $k\to\infty$,
\begin{equation}\label{e:sign}
 |t_n|\longrightarrow\sqrt2,\quad
 \log|t_{n+1}|=a_E2^k+O_E(1),\quad
 \sgn t_{n+1}=\sgn t_n\quad\text{eventually}.
\end{equation}
Moreover, on $\Sigma$,
\begin{equation}\label{e:equiv}
 \begin{aligned}
 E\in B &\ \Longleftrightarrow\ \sup_n|\gamma_n|<\infty,\\
 E\in E_\lambda\cup E_{-\lambda}
      &\ \Longleftrightarrow\ |\gamma_n|\longrightarrow\infty .
 \end{aligned}
\end{equation}
For $i=0,1$ the limit
$\kappa_i(E)=\lim_{k\to\infty}2^{-k}\log(2+|t_{2k+i}(E)|)$
exists. It is positive exactly when the indicated parity escapes.
\end{proposition}
\begin{proof}
Put $X_n=\log(2+|t_n|)$. The band condition \eqref{e:band} and
the recursion \eqref{e:rec} give $X_{n+2}\le2X_n+C$ with an
absolute constant. Indeed if $|t_{n+2}|>2$ then $|t_{n+1}|\le2$.
Thus $2^{-k}(X_{2k+i}+C)$ decreases to a nonnegative limit,
which can be positive only if that parity escapes.

For $E\in E_\infty\setminus\rr$, every sufficiently late adjacent
pair has one entry of modulus at most $2$ and one of modulus
greater than $2+\delta$ for some $\delta>0$. The large entries
therefore have a fixed parity. At the other indices $n$,
\[
 |t_n^2-2|=\frac{|t_{n+2}+2|}{|t_{n+1}|}
 \le\frac4{2+\delta}<2 .
\]
Thus $|t_{n+2}|\ge c_\delta>0$ as well, and
$|t_{n+3}|\ge c_\delta(|t_{n+1}|^2-2)-2$. Unboundedness now
forces escape. The converse and disjointness follow from
\eqref{e:band} and the definition of $\rr$.

On $E_\tau$ the displayed quotient tends to zero for
$n=2k+r_\tau$, so $|t_n|\to\sqrt2$. Also $t_{n+1}+2=t_n(t_{n-1}^2-2)$
gives the eventual sign agreement. The large traces satisfy
$X_{n+3}=2X_{n+1}+O(1)$ and eventually
$|t_{n+3}|\ge |t_{n+1}|^2/2$. The latter inequality gives a
positive normalized limit by iteration from $|t_{n+1}|>4$.
The former bounds the tail of the normalized differences by
$O(2^{-k})$, giving \eqref{e:sign}. In particular,
\begin{equation}\label{e:expsmall}
 |t_n^2-2|\le e^{-c_E\sqrt{N_n}},\qquad
 |t_{n+1}|\ge e^{c_E\sqrt{N_n}}\qquad(n=2k+r_\tau,\ k\text{ large}).
\end{equation}

Finally $2\ell_{n+1}\gamma_{n+1}=t_n^2-2-t_{n+1}$ implies that
bounded traces give bounded products, that bounded pairs give
bounded products at their second index, and that arbitrarily
large $|t_n|$ give arbitrarily large $|\gamma_{n+1}|$ by
\eqref{e:band}. On $E_\tau$ use also $\gamma_{n+1}=t_n\gamma_n$ to get
\begin{equation}\label{e:growth}
 |\gamma_n|\asymp_E|\gamma_{n+1}|\asymp_E |t_{n+1}|
                      \quad(n=2k+r_\tau,\ k\text{ large}).
\end{equation}
These observations prove both equivalences in \eqref{e:equiv}.
\end{proof}

\subsection{Trace zeros and the density of states coordinate}\label{s:code}
Since $\gamma_{n+1}=t_n\gamma_n$, the zeros of $t_n$ are the
odd-indexed eigenvalues at level $n+1$. In particular their
$N$-values are $(2j+1)/(2N_n)$, $0\le j<N_n$.
For any open interval $I=(a,b)$ the grid at level $n\ge1$ gives
\begin{equation}\label{e:count}
 \left|\#\big(\sigma(J^{(n)})\cap I\big)-N_n\nu(I)\right|\le1.
\end{equation}
Indeed the count lies between the numbers of grid points in
$(N(a),N(b))$ and in $[N(a),N(b)]$, both intervals of length $\nu(I)$.

\begin{lemma}[Binary coding]\label{l:code}
Suppose $E\in\Sigma$ and $s=N(E)=0.b_1b_2\ldots$ is nondyadic. Then
\begin{equation}\label{e:bits}
 \sgn\gamma_n=-(-1)^{b_n},\qquad
 \sgn t_n=(-1)^{b_n+b_{n+1}}\quad(n\ge1),\qquad
 \sgn t_0=-(-1)^{b_1}.
\end{equation}

Under $\nu$ the signs of $t_i$, $i\ge0$, are independent, each
taking the two values $\pm1$ with equal probability.
\end{lemma}
\begin{proof}
For nondyadic $s=N(E)$ the grid gives
$2^n-1-\lfloor 2^n s\rfloor$ zeros of $\gamma_n$ to the right of $E$.
Monicity gives the sign of $\gamma_n$ and division gives
$t_n=\gamma_{n+1}/\gamma_n$. This proves \eqref{e:bits}.
The map from the first $n$ bits to the first $n$ trace signs is
bijective. Since $N_*\nu$ is uniform on $[0,1]$, each string of
$n$ signs has probability $2^{-n}$.
\end{proof}

Each level set of $N$ meets $\Sigma$ in at most two points by
$\supp\nu=\Sigma$. Thus the spectral points with dyadic $N$-value
form a countable set, null for every continuous spectral measure.

\section{Reflection and subordinate solutions}\label{s:sub}
The centered operators have the same right half-line potential.
The two parity subspaces lead to different initial data. We use
reflection to determine which trace orbits can support the
corresponding subordinate solutions.

\subsection{The two half-line operators}\label{s:halfmodel}
Write $e_j^\pm=(\delta_j\pm\delta_{-j})/\sqrt2$ for $j\ge1$.
In the odd basis $(e_j^-)_{j\ge1}$ the restriction of $H_\tau$ is the
Dirichlet operator $J_D$ on $\N=\{1,2,\ldots\}$ with potential $w$.
In the even basis $\delta_0,e_1^+,e_2^+,\ldots$ it is
\[
 J_\tau=
 \begin{pmatrix}
 \tau&\sqrt2&0&0&\cdots\\
 \sqrt2&w(1)&1&0&\cdots\\
 0&1&w(2)&1&\ddots\\
 0&0&1&w(3)&\ddots\\
 \vdots&\vdots&\ddots&\ddots&\ddots
 \end{pmatrix}.
\]
Each first basis vector is cyclic by the recurrence. Removing the first
site from $J_\tau$ gives $J_D$, so their essential spectra coincide.
Their direct sum has spectrum $\Sigma$ and no eigenvalues. It follows
that both spectra, and the supports of $\mu_\tau$ and $\nu_D$, equal
$\Sigma$.

For $v=(u(1),u(0))^\T$ let $u_v$ solve the equation at sites $j\ge1$.
Then $P_jv=(u_v(j+1),u_v(j))^\T$. Use the notation
\begin{equation}\label{e:initial}
 v_D=\vv10,\qquad v_b=\vv{(E-b)/2}{1}\quad(b\in\R),\qquad
 u_D=u_{v_D},\qquad u_b=u_{v_b}.
\end{equation}
The regular solutions of $J_D$ and $J_\tau$ are, respectively,
$(u_D(j))_{j\ge1}$ and $(1,\sqrt2 u_\tau(1),\sqrt2 u_\tau(2),\ldots)$.
In particular the polynomials $u_D(j,\cdot)$, $j\ge1$, are
orthonormal in $L^2(\nu_D)$, and $\sqrt2 u_\tau(j,\cdot)$, $j\ge1$,
are orthonormal in $L^2(\mu_\tau)$. This follows by applying the
regular polynomials to the first basis vector.

A nonzero solution is \emph{subordinate} at $+\infty$ if its
norm on $[1,L]$ divided by that of any independent solution
tends to zero as $L\to\infty$. Comparison solutions need only
satisfy the recurrence away from the first site. By half-line
subordinacy \cite{GP,KP}, the singular part of the first-site
measure is carried by energies at which the regular solution is
subordinate. Indeed, for a first-site measure $\omega$ the Weyl
function satisfies
$\operatorname{Im}m(E+ih)\ge\omega(I_h(E))/(2h)$.
The right side tends to infinity almost everywhere for the singular
part by differentiation. The boundary value thus selects the regular
solution by \cite[Lemma~3.14]{Teschl}. Rescaling the positive
coordinates by $\sqrt2$ and adding one initial coordinate preserve
subordinacy. Both restrictions are purely singular, so
\begin{equation}\label{e:sub}
 u_D\text{ is subordinate for }\nu_D\text{-a.e. }E,\qquad
 u_\tau\text{ is subordinate for }\mu_\tau\text{-a.e. }E.
\end{equation}

\subsection{Reflection of a finite prefix}
Put $L=N_n$, $C=P_{L-1}$ and $U=\mx0110$. We use $C$ locally for the
prefix matrix to distinguish it from the residue class $C_n$. Define
\[
 \|v\|_{n,*}^2=\sum_{j=0}^{L-1}\|P_jv\|^2
       =|u_v(0)|^2+2\sum_{j=1}^{L-1}|u_v(j)|^2+|u_v(L)|^2.
\]
If $u_v$ is subordinate and $u_z$ independent, then
$\|v\|_{n,*}/\|z\|_{n,*}\to0$. Indeed, the denominator dominates
the norm on $[1,L]$, which must diverge for an independent solution.

\begin{lemma}[Reflection isometry]\label{l:reflect}
The map $UC$ preserves $\|\cdot\|_{n,*}$. In the basis $(v_b,v_D)$
it has matrix
\begin{equation}\label{e:reflect}
 [UC]=\mx{F_n/2}{\gamma_n}{\beta_n}{-F_n/2},\qquad
 F_n=2u_b(N_n)=t_n+(\ell_n-b)\gamma_n,\qquad
 \beta_n\gamma_n=1-F_n^2/4 .
\end{equation}
Here $F_n,\beta_n$ depend on $b$ and $F_{n+1}=t_nF_n-2$.
In particular,
\begin{align}
 \big||F_n|-2\big|&\le 2|\gamma_n|
            \frac{\|v_b\|_{n,*}}{\|v_D\|_{n,*}},\label{e:evineq}\\
 |\gamma_n|&\le (1+|t_n|/2)
            \frac{\|v_D\|_{n,*}}{\|v_{\ell_n}\|_{n,*}}.\label{e:oddineq}
\end{align}
\end{lemma}
\begin{proof}
The reflected solution $u_v(L-j)$ satisfies the same equation for
$1\le j<L$. Its initial vector is $UCv$, so
\begin{equation}\label{e:pal}
 P_jUC=UP_{L-1-j}\qquad(0\le j<L).
\end{equation}
Summation gives the isometry. Since $UCU=C^{-1}$ and
$A_n=T_L C$, we may write
\begin{equation}\label{e:prefix}
 C=\mx{\gamma_n}{b_n'}{-b_n'}{d_n'},\qquad
 t_n=(E-\ell_n)\gamma_n+2b_n'.
\end{equation}
Applying $UC$ to the two basis vectors gives the displayed columns
in \eqref{e:reflect}, with $F_n=(E-b)\gamma_n+2b_n'$. The determinant
is $-1$. The recursion for $F_n$ follows from \eqref{e:prod}.
Applying the triangle inequality to the first column yields
\[
 |\beta_n|\|v_D\|_{n,*}\le(1+|F_n|/2)\|v_b\|_{n,*}.
\]
Multiply by $|\gamma_n|$ and cancel $1+|F_n|/2$ to obtain
\eqref{e:evineq}. The second column with $b=\ell_n$ gives
\eqref{e:oddineq}.
\end{proof}

\subsection{Selection of the boundary direction}\label{s:choose}
We record a short consequence of the trace recursion, also used
in Section~\ref{s:fixed}.
\begin{lemma}[Three limiting trace values]\label{l:three}
If $\dist(t_n,\{-2,0,2\})\to0$, then $t_n\to2$ and some $t_k=0$.
\end{lemma}
\begin{proof}
The recursion maps any limiting adjacent pair to a next entry in
$\{-6,-2,2\}$. Hence zero cannot be a limit point and $t_n^2\to4$.
A subsequence tending to $-2$ would give $-6$ at the next step.
Thus $t_n\to2$. The products $\gamma_n$ are bounded by \eqref{e:prod},
which is impossible if all factors are nonzero.
\end{proof}

\begin{proposition}[Subordinate directions]\label{p:selection}
Fix $E\in\Sigma$. If $u_D$ is subordinate, then
$\limsup_n|t_n|\le2$ and $\gamma_n\to0$. If $u_b$ is subordinate
for $b\in\R$, then $b=\pm\lambda$ and $E\in E_b$.
In particular the fixed right half-line admits no nonzero
square-summable solution on $\Sigma$.
\end{proposition}
\begin{proof}
In \eqref{e:oddineq} the ratio tends to zero in the Dirichlet case
since $v_{\ell_n}$ takes only two values, each independent of $v_D$.
If $n\ge1$ and $|t_n|>2$, then $|t_{n-1}|\le2$ by \eqref{e:band}.
Consequently
\[
 \frac{|t_n|-2}{2|\lambda|}\le|\gamma_n|,\qquad
 \frac{|t_n|-2}{|t_n|+2}\le|\lambda|
                 \frac{\|v_D\|_{n,*}}{\|v_{\ell_n}\|_{n,*}}.
\]
This proves the asserted upper limit, and \eqref{e:oddineq} now gives
$\gamma_n\to0$.

\emph{The other initial lines.}
Suppose $u_b$ is subordinate. We claim that along any subsequence
on which $\gamma_n$ is bounded one has $\gamma_{n+2}\to0$.
Indeed \eqref{e:evineq} gives $|F_n|\to2$, so
$t_n=F_n-(\ell_n-b)\gamma_n$ and $\gamma_{n+1}=t_n\gamma_n$
are bounded. Repeating twice gives $|F_{n+1}|,|F_{n+2}|\to2$.
Pass to any joint limit of these bounded quantities. The relations
\[
 t_n F_n=F_{n+1}+2,\qquad t_{n+1}F_{n+1}=F_{n+2}+2
\]
show that if both limiting traces are nonzero then $F_{n+1}$
and $F_{n+2}$ tend to $2$ along this refinement. Thus
$t_n^2\to4$ and $t_{n+1}\to2$, so $\gamma_{n+1}\to0$
by \eqref{e:prod}. If either limiting trace vanishes, use
$\gamma_{n+2}=t_{n+1}t_n\gamma_n$ directly. In both cases the
claimed limit is zero.

If $|\gamma_n|\le K$ infinitely often for some $K>0$, the claim
gives $|\gamma_n|\le K\Rightarrow|\gamma_{n+2}|\le K$ for all
large $n$. Iterating from one late return bounds that parity,
and the one-step argument above bounds the other. Now the claim
gives $\gamma_n\to0$ on the full sequence, whence $|t_n|\to2$
by \eqref{e:evineq}. By Lemma~\ref{l:three} some $t_k=0$.

At a trace zero, the level-$(k+1)$ matrices $-S_k$ and $-I$
preserve the modulus of the second coordinate. Thus $|u_b|=1$ at
their boundaries, while $u_D$ is bounded as shown in
Section~\ref{s:interlace}. This contradicts subordinacy of $u_b$.

We conclude that $|\gamma_n|\to\infty$. Dividing \eqref{e:evineq}
by $|\gamma_n|$ yields $t_n/\gamma_n=b-\ell_n+o(1)$. By \eqref{e:band}
one of $b-\lambda,b+\lambda$ vanishes, and the other forces precisely
the escape in $E_b$.

Finally, a square-summable solution would be subordinate by constancy
of the Wronskian. We can take it real. Every real initial line is
represented by $v_D$ or some $v_b$. An odd extension in the first
case or an even extension for $H_b$ in the second would give a
whole-line eigenfunction, contradicting \cite{DPD}.
\end{proof}

We can now locate the two cyclic measures. By \eqref{e:sub},
each regular solution is subordinate almost everywhere with
respect to its spectral measure. Proposition~\ref{p:selection}
places the corresponding energies in $B$ and $E_\tau$, respectively.
Together with Section~\ref{s:halfmodel}, this gives
\begin{equation}\label{e:cyclic}
 \nu_D(B)=1,\qquad \mu_\tau(E_\tau)=1,\qquad
 \supp\nu_D=\supp\mu_\tau=\Sigma.
\end{equation}
The dimension proofs below concern these cyclic measures.
We pass to arbitrary vectors and phases in Section~\ref{s:proj}.

\subsection{From transfer matrices to spectral mass}\label{s:mass}
Let $\cT_L(E)$ be the largest Euclidean operator norm over all
transfer matrices of legal words of length at most $L$, including
the empty word. The following two estimates use the same
inhomogeneous recurrence. The first will be useful on bounded
orbits typical for $\nu_D$, the second when a lower bound on
solution norms is available. For comparison see \cite{JL1}.

\begin{lemma}[Local mass bounds]\label{l:mass}
Put $M=\mu_{\xi,\delta_p}(I_h(E))$ and $T=\cT_{L+1}(E)$.
For every integer $L\ge1$,
\[
                      M\le\frac{T^2}{L}(\sqrt2+hL)^2.
\]
If all solutions at $E$ satisfy
$\sum_{j=p}^{p+L}|u(j)|^2\ge D_L |u(p)|^2$ with $D_L>0$,
then also
\[
                         M\le (1+hLT)^2/D_L.
\]
\end{lemma}
\begin{proof}
Assume $M>0$. The unit vector
$v=\id_{I_h(E)}(H_\xi)\delta_p/\sqrt M$ satisfies
$v(p)=\sqrt M$ and $\|g\|\le h$ for $g=(H_\xi-E)v$.
Write $X_i=(v(p+i+1),v(p+i))^\T$ and let $P_{i,r}$ transfer
from bond $p+r$ to bond $p+i$ at $E$, with $P_{r,r}=I$.
Iteration of the recurrence in the two directions gives,
for $0\le i<L$ and $e_1=(1,0)^\T$,
\[
 X_i=P_{i,0}X_0+\sum_{r=1}^iP_{i,r}e_1 g(p+r),\qquad
 X_0=P_{i,0}^{-1}X_i-\sum_{r=1}^iP_{r,0}^{-1}e_1 g(p+r).
\]
Both sums have norm at most $\sqrt L\,Th$ by Cauchy--Schwarz,
since inversion preserves the Euclidean operator norm in
$\mathrm{SL}(2,\R)$. Averaging the second identity in norm and
using $\sum_{i<L}\|X_i\|^2\le2$ gives
$\sqrt M\le T(\sqrt{2/L}+\sqrt L\,h)$.

For the other bound let $u$ solve the homogeneous equation with
initial data $X_0$. The first identity gives
$\|u-v\|_{\ell^2[p,p+L]}\le LTh$. Hence
$D_L M\le\|u\|_{\ell^2[p,p+L]}^2\le(1+LTh)^2$.
\end{proof}

\section{The odd measure and the dimension of the spectrum}\label{s:odd}
We prove Theorem~\ref{t:odd} and then Corollary~\ref{c:full}.
Equation~\eqref{e:cyclic} gives the carrier and the support. To
determine the local dimension we first identify the limiting
distribution of the traces and then bound transfer matrices at
every length.

\subsection{Chebyshev moments}\label{s:cheb}
\begin{lemma}[Arcsine law]\label{l:arc}
For $\nu_D$-almost every $E$ the empirical trace distribution satisfies
\begin{equation}\label{e:arc}
 \frac1K\sum_{n=0}^{K-1}\delta_{t_n(E)}
 \ \xrightarrow[K\to\infty]{\rm weakly}\
 \frac{\id_{(-2,2)}(x)}{\pi\sqrt{4-x^2}}\dd x .
\end{equation}
\end{lemma}
\begin{proof}
Fix $E$ with $\gamma_n\to0$ and bounded $t_n$, as holds
$\nu_D$-almost everywhere by \eqref{e:sub} and Proposition~\ref{p:selection}.
The asymptotic recursion $t_{n+1}=t_n^2-2+o(1)$ allows many
limiting laws. We identify the moments using the regular solution.

Put $L=N_n$, $x=t_n/2$ and $e=v_D$. The palindrome identity
\eqref{e:prefix} gives $A_ne=xe+\gamma_n v_{\ell_n}$.
Write $T_j^{\rm Ch}$ and $U_j^{\rm Ch}$ for the Chebyshev
polynomials of the first and second kinds, with $U_{-1}^{\rm Ch}=0$.
Then
\begin{equation}\label{e:ch}
 A_n^j e=T_j^{\rm Ch}(x)e+
                \gamma_n U_{j-1}^{\rm Ch}(x)v_{\ell_n}\qquad(j\ge0).
\end{equation}
Indeed both sides agree at $j=0,1$ and satisfy $z_{j+1}=2xz_j-z_{j-1}$
by Cayley--Hamilton and the Chebyshev recursion
\cite[\S\S18.5(i), 18.9(i)]{DLMF}. For fixed $j$ the second term is
$O_{E,j}(|\gamma_n|)$.

The $i$th consecutive block of length $L$ on the right has matrix
$(I+c_iU_{12})A_n$ with $c_i\in\{0,2\ell_n\}$. Put $v_i=P_{iL}e$.
The shear leaves the second coordinate unchanged, so
\[
 v_i=A_nv_{i-1}+c_i(v_i)_2 e,\qquad v_j=A_n^j e+\sum_{i=1}^j c_i(v_i)_2 A_n^{j-i}e.
\]
In the second coordinate the term $i=j$ vanishes. Induction using
\eqref{e:ch} gives $(v_i)_2=O_{E,j}(|\gamma_n|)$ for $1\le i\le j$.
Taking first coordinates now gives
\begin{equation}\label{e:pol}
           u_D(j2^n+1)=T_j^{\rm Ch}(t_n/2)+o(1).
\end{equation}
For $j\ge1$ the left sides are orthonormal in $L^2(\nu_D)$ as $n$
varies. The average of the first $K$ terms has squared $L^2(\nu_D)$ norm $1/K$.
For $K=l^2$ these squared norms are summable in $l$, so the
averages tend to zero almost everywhere along the squares.
At every energy under consideration the terms are bounded by
\eqref{e:pol}. For $l^2\le K<(l+1)^2$ the difference between the
averages at $K$ and at $l^2$ is therefore $O_{E,j}(1/l)$. Taking the
countable intersection over $j\ge1$ gives
\[
 \lim_{K\to\infty}\frac1K\sum_{n=0}^{K-1}T_j^{\rm Ch}(t_n(E)/2)=0
 \qquad(j\ge1)
\]
on a set of full $\nu_D$-measure.
The arcsine law has the same moments, since the substitution
$x=2\cos\theta$ gives $\pi^{-1}\int_0^\pi\cos(j\theta)\dd\theta=0$.
The constant moment is one. As $T_j^{\rm Ch}(x/2)$ has degree $j$,
this proves convergence for every polynomial, hence for every
continuous function on a compact interval containing the trace
orbit and $[-2,2]$ by uniform approximation.
\end{proof}

\subsection{Transfer matrices at all lengths}\label{s:length}
For $M\ge2$ let $B_M=\{E\in\Sigma:\sup_n|t_n(E)|\le M\}$.
Denote by $\cA$ the set of energies in $\Sigma$ with $\gamma_n\to0$
and the convergence in \eqref{e:arc}. By \eqref{e:equiv},
$\cA\subset B$, and $\nu_D(\cA)=1$.

\begin{proposition}[Transfer bounds at all lengths]\label{p:alllengths}
For each $M\ge2$ there are finite constants $C_M,p_M$ such that
\begin{equation}\label{e:alllengths}
 \cT_L(E)\le C_M L^{p_M}\quad(E\in B_M),\qquad
 \cT_L(E)=L^{o(1)}\quad(E\in\cA).
\end{equation}
The second estimate is pointwise in energy and uniform in the
phase and the position of the interval.
\end{proposition}
\begin{proof}
\emph{Reading binary digits.}
Suppose $0\le m<N_n$. Let $r$ be a row of $P_m$ and put $w=rA_n$.
Appending a digit $b\in\{0,1\}$ at position $n$ changes $m$ to
$m+bN_n$. The corresponding row is $r'=r A_n^b$, since both blocks
agree up to their last site. Write $w'=r'A_{n+1}$, $x=t_n$,
$c=2\ell_n$, $d=c\gamma_n$ and $U'=U_{12}$. The two updates are
\begin{equation}\label{e:rows}
 \begin{array}{c|cc}
 b&r'&w'\\ \hline
 0&r&xw-r+c\,rU'(xA_n-I)\\
 1&w&[x(x+d)-1]w-xr+c(xr-w)U'.
 \end{array}
\end{equation}
The first follows from \eqref{e:matrix}, and the second additionally
uses $A_nS_nA_n=(x+d)A_n-S_n^{-1}$, obtained from Cayley--Hamilton
for $A_nS_n$.

Since $rU'=(0,r_1)$, only the second row of $A_n$ enters
$rU'(xA_n-I)$. This row is $(\gamma_n,(x-(E-\ell_n)\gamma_n)/2)$
by \eqref{e:prefix}. In the order $(r_1,w_1,r_2,w_2)^\T$ the update
therefore has the form
\[
 D_{n,b}=\mx{R^{(1)}_{n,b}}{0}{C_{n,b}}{R^{(2)}_{n,b}},
 \qquad R^{(a)}_{n,b}=M_b(x)+O_M(|\gamma_n|),\quad a=1,2,
\]
where
\[
 M_0(x)=\mx10{-1}x,\qquad M_1(x)=\mx01{-x}{x^2-1}.
\]
On $B_M$ all entries are uniformly bounded by \eqref{e:prod}.
Thus products of $n$ updates have norm at most $\exp(O_M(n))$.

\smallskip
\emph{Diagonal products.}
For $E\in\cA$ first consider $k$ consecutive digits. Write
$\log^+ y=\log\max(1,y)$ and set
\[
 \begin{aligned}
 h_{j,k}&=\max_{a,b_0,\ldots,b_{k-1}}
  \log^+\|R^{(a)}_{j+k-1,b_{k-1}}\cdots R^{(a)}_{j,b_0}\|,\\
 G_k(x)&=\max_{b_0,\ldots,b_{k-1}}
  \log^+\|M_{b_{k-1}}(x_{k-1})\cdots M_{b_0}(x_0)\|,
       \qquad x_0=x,\quad x_{i+1}=x_i^2-2 .
 \end{aligned}
\]
For fixed $k$ the first maximum is continuous in $(t_j,\gamma_j)$
for each starting parity by \eqref{e:matrix}--\eqref{e:prod} and
\eqref{e:rows}. At $\gamma_j=0$ both parities give $G_k(t_j)$.
Uniform continuity on compact sets thus gives $h_{j,k}=G_k(t_j)+o(1)$.

For $x=2\cos\theta$ we have $x_i=2\cos(2^i\theta)$. Put
\[
 \Phi_i(m)=\mx{\cos(m\theta)}{\sin(m\theta)}
             {\cos((m+2^i)\theta)}{\sin((m+2^i)\theta)} .
\]
The addition formulas give $M_b(x_i)\Phi_i(m)=\Phi_{i+1}(m+b2^i)$.
Iterating from $m=0$ gives the product in $G_k$ as
$\Phi_k(\sum_{i<k}b_i2^i)\Phi_0(0)^{-1}$. Only the initial matrix
is inverted. Its determinant is $\sin\theta$, and both the adjugate
and the final matrix have norm at most $\sqrt2$. Thus
$G_k(2\cos\theta)\le\log(2/\sin\theta)$ for $0<\theta<\pi$.
By \eqref{e:arc},
\[
 \lim_{n\to\infty}\frac1n\sum_{j=0}^{n-k}h_{j,k}
  =\frac1\pi\int_0^\pi G_k(2\cos\theta)\dd\theta
  \le \frac1\pi\int_0^\pi\log\frac2{\sin\theta}\dd\theta=\log4 .
\]
The integral follows from $\sin(2t)=2\sin t\cos t$ on $(0,\pi/2)$.
Weak convergence is used only for the continuous function $G_k$ on
a compact interval containing the trace orbit and $[-2,2]$.

\smallskip
\emph{From subintervals to the full product.}
Let $H_n$ be the maximum of $\log^+\|P\|$ over diagonal products $P$,
allowing both blocks, all digits and all subintervals of $[0,n)$.
For each residue modulo $k$, split such a subinterval into groups
of $k$ consecutive digits starting in that residue class. The two
ends cost at most $2C_E k$. Averaging over the $k$ residues counts
each possible full group once. Since $h_{j,k}\ge0$ we may include
all starting indices, giving
\[
 H_n\le 2C_E k+\frac1k\sum_{j=0}^{n-k}h_{j,k},\qquad
 \limsup_{n\to\infty}\frac{H_n}{n}\le\frac{\log4}{k}.
\]
Letting $k\to\infty$ gives $H_n=o(n)$. The lower left block of
a product of $n$ updates is a sum of $n$ terms, each containing
one $C_{i,b_i}$ between two diagonal products. Therefore
\[
 \max_{b_0,\ldots,b_{n-1}}\|D_{n-1,b_{n-1}}\cdots D_{0,b_0}\|
 \le e^{H_n}+C_E n e^{2H_n}=\exp(o(n)).
\]

Start with a row of $I$ and the corresponding row of $A_0$.
After $n$ digits we obtain the rows of every proper prefix
matrix. When all digits vanish, the auxiliary row $w$ gives a row of
$A_n$, and the other complete matrix is $S_nA_n$. Thus the largest
prefix norm $K_n$, including both complete blocks, is $\exp(o(n))$
on $\cA$ and at most $\exp(O_M(n))$ on $B_M$. Any word of length
at most $2^n$ lies in at most two consecutive aligned blocks.
Its matrix uses at most three prefix matrices or inverses, so
$\cT_L\le K_n^3$ for $n=\lceil\log_2 L\rceil$. This proves
\eqref{e:alllengths}.
\end{proof}

\subsection{The dimension of the odd measure}\label{s:dimodd}
\begin{lemma}[Local mass at typical odd energies]\label{l:nearone}
For $E\in\cA$, $0<\eta<1/2$ and sufficiently small $h>0$,
\begin{equation}\label{e:upperone}
 \sup_{\xi,p}\mu_{\xi,\delta_p}(I_h(E))
 \le C'_{E,\eta}h^{1-2\eta}.
\end{equation}
The same estimate holds for $\nu$ and $\nu_D$ with an adjusted constant.
\end{lemma}
\begin{proof}
Take $L=\lfloor h^{-1}\rfloor$ in the first estimate of
Lemma~\ref{l:mass}. By Proposition~\ref{p:alllengths},
$\cT_{L+1}(E)\le C_{E,\eta}L^\eta$, so $M\le C'_{E,\eta}L^{2\eta-1}$.
This proves \eqref{e:upperone} after adjusting the constant.
Integration gives the bound for $\nu$. For $\nu_D$ use
\eqref{e:odd} and the triangle inequality, at a cost of a factor two.
\end{proof}

\ProofPoint{odd}{Theorem 1}
\begin{proof}[Proof of Theorem~\ref{t:odd}]
The carrier and support follow from \eqref{e:cyclic}.
For $E\in\cA$, dividing the logarithm of \eqref{e:upperone} for
$\nu_D$ by $\log h<0$ and letting $h\downarrow0$ gives
$\underline d_{\nu_D}(E)\ge1-2\eta$. Let $\eta\downarrow0$
and recall $\nu_D(\cA)=1$.

For any finite measure on the line the upper local dimension is
at most one almost everywhere for that measure. Indeed, on each
bounded interval the union of dyadic cells of length $2^{-j}$
and mass below $2^{-j(1+\varepsilon)}$ has mass
$O(2^{-j\varepsilon})$. Almost every point therefore lies in such
cells only finitely often. Comparing balls with the dyadic cells
they contain and letting $\varepsilon\downarrow0$ proves the bound.
Thus $d_{\nu_D}=1$ almost everywhere for $\nu_D$.
\end{proof}

\subsection{Full dimension in every interval}\label{s:dimloc}
\ProofPoint{full}{Corollary 1}
\begin{proof}[Proof of Corollary~\ref{c:full}]
If a finite measure $\omega$ gives positive mass to a Borel set $A$
on which $\underline d_\omega\ge s>0$ almost everywhere, then
$\Dimo A\ge s$. Indeed, for $0<r<s$, choose a positive-mass
subset $K\subset A$ and a common $h_0>0$ such that
$\omega(I_h(E))\le h^r$ for $E\in K$ and $0<h<h_0$.
This follows by taking the union over thresholds $1/m$ and testing
rational radii. For any cover by intervals $J_i$ meeting $K$ with
$0<|J_i|<h_0/2$, center an interval of radius $2|J_i|$ at a point
of $K\cap J_i$. Then
$\omega(K)\le 2^r\sum_i |J_i|^r$, proving the claim as $r\uparrow s$.

For any open interval $I$ meeting $\Sigma$, Theorem~\ref{t:odd}
gives $\nu_D(B\cap I)=\nu_D(I)>0$ and $s=1$. Hence
$1\le\Dimo(B\cap I)\le\Dimo(\Sigma\cap I)\le1$.
\end{proof}

\section{The even measures and the density of states coordinate}\label{s:log}
By \eqref{e:cyclic}, $\mu_\tau$ is carried by $E_\tau$.
We estimate its local mass and that of $\nu$ at the same escape
energy. The two logarithmic orders will give dimension $1/2$ in
the coordinate $s=N(E)$.

\subsection{A covering of the escape sets}
\begin{lemma}[Small trace neighborhoods]\label{l:cover}
For $0<\varepsilon<1$ and $n\ge1$, the set
$\{E\in\Sigma:|t_n(E)^2-2|\le\varepsilon\}$ can be covered by
$2N_n$ intervals of radius $\varepsilon$. In particular,
$\Dimo E_\tau=\Dimp E_\tau=0$.
\end{lemma}
\begin{proof}
Repeat $W_n$ twice with boundary condition
$u(j+2N_n)=e^{i\theta}u(j)$. The resulting Hermitian matrix has
eigenvalue $E$ precisely when $A_n^2$ has multiplier $e^{i\theta}$,
that is, $t_n^2-2=2\cos\theta$. For the energies in the lemma take
$|\theta-\pi/2|\le\arcsin(\varepsilon/2)\le\varepsilon$.
Only the corner entries change, by at most $\varepsilon$ in operator
norm. The min--max principle gives the cover centered at the
$2N_n$ eigenvalues for $\theta=\pi/2$.

Fix $q\ge1$ and impose the trace bound with
$\varepsilon_n=\exp(-\sqrt{N_n}/q)$ for all $n=2k+r_\tau$, $k\ge q$.
The resulting set has upper box dimension zero. At radii between
$\varepsilon_{n+2}$ and $\varepsilon_n$ its covering number is
at most $2N_{n+2}$, while $|\log\varepsilon_n|=\sqrt{N_n}/q$.
By \eqref{e:expsmall} the union over integer $q$ covers $E_\tau$,
so countable stability of packing dimension gives the claim.
\end{proof}

\subsection{Subdivision into four blocks}\label{s:four}
\begin{lemma}[Four-block identities]\label{l:four}
For $s\in C_n$, $L=N_n$ and every solution,
\begin{equation}\label{e:dec}
 u(s+L)+u(s-L)=\big[t_n+(\ell_n-V_\xi(s))\gamma_n\big]u(s).
\end{equation}
If $s_0\in C_{n+2}$ and $y_i=u(s_0+iL)$, $0\le i\le4$, then
\begin{equation}\label{e:four}
 t_{n+1}y_2=y_0+y_4,\qquad t_n y_1=y_0+y_2,\qquad
 t_n y_3=y_2+y_4 .
\end{equation}
In particular, if $|t_n|\ge4/3$ and $|t_{n+1}|\ge12$, then
\begin{equation}\label{e:contr}
 |y_2|\le a/6,\qquad \max(|y_1|,|y_3|)\le 7a/8,\qquad
 a=\max(|y_0|,|y_4|).
\end{equation}
\end{lemma}
\begin{proof}
Reading the common palindrome outwards from $s$ gives
$u(s\pm L)=\gamma_n u(s\pm1)+b'_n u(s)$ by \eqref{e:prefix}.
Add and use the equation at $s$ to get \eqref{e:dec}.
Apply this identity at the midpoint $s_0+2L$ at level $n+1$,
then at $s_0+L,s_0+3L$ at level $n$. In each case the site is
filled at the indicated level, so the correction vanishes.
This proves \eqref{e:four}. Now $|y_2|\le2a/12$ and
$|y_1|,|y_3|\le(3/4)(a+a/6)$.
\end{proof}

\subsection{A uniform bound for the density of states}
\begin{lemma}[Global upper bounds]\label{l:global}
For all $E\in\Sigma$ and $L\ge1$ one has
$\cT_L(E)\le\exp(C\sqrt L)$, where $C$ depends only on $\lambda$.
Moreover, uniformly on $\Sigma$,
\begin{equation}\label{e:nuup}
          \nu(I_h(E))\le C/\log^2(1/h)\qquad(0<h<1/2).
\end{equation}
\end{lemma}
\begin{proof}
The estimate $X_{n+2}\le2X_n+C$ in the proof of
Proposition~\ref{p:split} gives $X_n=\log(2+|t_n|)\le C'2^{n/2}$
uniformly on $\Sigma$.
Since $\|A_{n+1}\|\le\|S_n\|(1+|t_n|)\|A_n\|$ by \eqref{e:matrix},
both level-$n$ matrices have log norm $O(2^{n/2})$. Decompose a
word into maximal aligned blocks. At each level there are at most
two, as each parent must cross an endpoint. Summing the geometric
series gives the transfer bound.

Let $L=N_n$ and $J=J^{(n)}$ as in Section~\ref{s:interlace}.
If $I_h(E)$ contained two eigenvalues of $J$, its spectral
subspace would contain a unit vector $v$ with $v(1)=0$. As $v(0)=0$ and
$\|(J-E)v\|\le h$, the forward estimate in the proof of
Lemma~\ref{l:mass} from this zero pair gives
\[
 |v(j)|\le\cT_L(E)\sqrt L\,h,\qquad
                 1=\|v\|\le L\cT_L(E)h.
\]
Thus for $h_L=\exp(-A\sqrt L)$ with $A$ sufficiently large,
$I_{h_L}(E)$ contains at most one eigenvalue. By \eqref{e:count},
$\nu(I_{h_L}(E))\le2/L$. Choosing
$h_{2L}<h\le h_L$ proves \eqref{e:nuup} for small $h$, and increasing
the constant covers the remaining radii.
\end{proof}

\subsection{The norm of a solution between two endpoints}
\begin{lemma}[Norm on a block]\label{l:norm}
Fix $E\in E_\tau$. For all sufficiently large $n$ with $\ell_n=\tau$,
all phases, every $s\in C_n$ and every solution, with $L=N_n$,
\begin{equation}\label{e:norm}
 \sum_{j=s}^{s+L}|u(j)|^2\asymp_E
 \sqrt L\big(|u(s)|^2+|u(s+L)|^2\big).
\end{equation}
\end{lemma}
\begin{proof}
Give each endpoint half weight. When subdividing a block of level
$m+2$ into four blocks of level $m$, the sum of weighted endpoint
squares changes from $M=(|y_0|^2+|y_4|^2)/2$ to
$M'=M+\sum_{i=1}^3|y_i|^2$. For $\ell_m=\tau$ put
$\varepsilon_m=e^{-c_E\sqrt{N_m}}$. By \eqref{e:four} and
\eqref{e:expsmall},
\[
 |y_2|\le2\varepsilon_m\sqrt M,\qquad
 M'=M+2M/t_m^2+O_E(\varepsilon_m M)
       =(2+O_E(\varepsilon_m))M .
\]
Sum over all blocks and iterate for $m=n-2,n-4,\ldots,n_0$,
where $n_0$ is fixed and sufficiently large. The relative errors
are summable, so the total factor is comparable to $2^{(n-n_0)/2}$.
At level $n_0$ the two endpoint values determine all interior values
by \eqref{e:prefix}, since a trace zero would preclude escape and
hence $\gamma_{n_0}\ne0$. The interior word is fixed, so the sum
of squares on each such block is comparable to its endpoint sum.
This proves \eqref{e:norm}.
\end{proof}

\subsection{The two logarithmic estimates}
\begin{proposition}[Logarithmic mass bounds]\label{p:logs}
For each $E\in E_\tau$ we have, as $h\downarrow0$,
\[
   \mu_\tau(I_h(E))\asymp_E(\log(1/h))^{-1},\qquad
   \nu(I_h(E))\asymp_E(\log(1/h))^{-2}.
\]
\end{proposition}
\begin{proof}
Use lengths $L=N_n$ with $\ell_n=\tau$. They have successive ratio
four. Since $0\in C_n$ in the centered phase, Lemma~\ref{l:norm}
gives $D_L=c_E\sqrt L$ in Lemma~\ref{l:mass} at $p=0$.
Write $R=\log(1/h)$. For the upper bound take the largest such $L$
with $\sqrt L\le R/(2C)$, where $C$ is the transfer constant in
Lemma~\ref{l:global}. Then $\sqrt L\asymp R$ and
$hL\exp(C\sqrt{L+1})\le1$ for small $h$, giving
$\mu_\tau(I_h(E))=O_E(R^{-1})$. Equation~\eqref{e:nuup} bounds $\nu$.

For both lower bounds use the even solution $u=u_\tau$ on the whole
line. By \eqref{e:reflect} and \eqref{e:expsmall},
\[
 u(0)=1,\qquad u(L)=t_n/2,\qquad
 u(2L)=(t_n^2-2)/2=O_E(e^{-c_E\sqrt L}).
\]
Reading the palindrome backwards gives
$1=\gamma_{n+1}u(2L-1)+b'_{n+1}u(2L)$.
Since $|b'_{n+1}|\lesssim_E|\gamma_{n+1}|\asymp_E|t_{n+1}|$
by \eqref{e:prefix} and \eqref{e:growth}, $u(2L-1)$ is also
exponentially small in $\sqrt L$. Truncate $u$ to $|j|<2L$,
obtaining $v$. The residual is supported at $\pm2L,\pm(2L-1)$.
Applying \eqref{e:norm} to the four blocks gives
\begin{equation}\label{e:cut}
 v(0)=1,\qquad \|v\|^2\le C_E\sqrt L,\qquad
 \|(H_\tau-E)v\|\le C_E e^{-c_E\sqrt L}.
\end{equation}
Take the smallest matching length with $\sqrt L\ge2R/c_E$.
Then $\sqrt L\asymp_E R$ and the residual is at most $h/2$ for small $h$. For
$\Pi=\id_{I_h(E)}(H_\tau)$ we get $\|(I-\Pi)v\|\le1/2$, whence
\[
 \tfrac12\le|\langle\Pi\delta_0,v\rangle|
       \le\sqrt{\mu_\tau(I_h(E))}\,\|v\| .
\]
This gives the lower bound for $\mu_\tau$.

For $\nu$, place two translates of $v$ in $J^{(n+4)}$,
centered at $4L$ and $12L$. Both centers have value $\tau$.
Within distance $2L$ the potential agrees with $V_\tau$ relative
to the center, by the formula for $v_2$. The two translates have disjoint
supports, as do their residuals. Since $\|v\|\ge1$,
every unit vector in the span of the translates has residual norm at most $h/2$.
The spectral projection onto $I_h(E)$ is therefore injective on
this span. There are at least two eigenvalues in the interval, so
\eqref{e:count} gives $\nu(I_h(E))\ge1/(16L)\gtrsim_E R^{-2}$.
\end{proof}

\subsection{The image of the even measure}\label{s:evenproof}
Write $\eta=N_*\mu_\tau$. After any finite binary prefix, prescribe
the digit $\id_{\{\tau>0\}}$ at every subsequent position of parity
$r_\tau$, leaving the other digits free. Let $K$ be the resulting
compact subset of $[0,1]$ and $\beta_K$ the probability obtained
by choosing the free digits independently and fairly.

\begin{lemma}[The free digits]\label{l:free}
The countable union of the sets $K$ carries $\eta$.
For each $K$ one has $\eta|_K\ll\beta_K$ and
$\beta_K(I_\delta(s))\asymp_K\sqrt\delta$ for $s\in K$ and
$0<\delta<1$.
\end{lemma}
\begin{proof}
For $E\in E_\tau$ and sufficiently late $n=2k+r_\tau$,
$2\tau\gamma_n=t_{n-1}^2-2-t_n>0$. Lemma~\ref{l:code} therefore
fixes $b_n=\id_{\{\tau>0\}}$ on this parity. This proves the carrier
claim by \eqref{e:cyclic}. Dyadic endpoints have zero mass for
both measures. Each compatible dyadic interval $J$ has
$\beta_K(J)\asymp_K\sqrt{|J|}$ by counting free digits. Taking
intervals of length between $\delta/2$ and $\delta$ gives the
stated ball estimates.

By Proposition~\ref{p:logs} cover $E_\tau$ by countably many
Borel sets $A$ on each of which, with fixed $c,C,h_0>0$,
\[
 \nu(I_h(E))\ge c/\log^2(1/h),\qquad
 \mu_\tau(I_h(E))\le C/\log(1/h)\qquad(0<h<h_0).
\]
Rational radii suffice by continuity. Let $J$ be a dyadic interval
of small length $\delta$. The interval $N^{-1}(J)$ has $\nu$-mass
$\delta$ because $N_*\nu$ is uniform. Take
$h=\exp(-\sqrt{c/(2\delta)})$. Every point of $A\cap N^{-1}(J)$
must lie within $h$ of a finite endpoint of $N^{-1}(J)$, since its
$h$-neighborhood has mass at least $2\delta$ under $\nu$.
Cover each of the two possible clusters by a ball of radius $2h$
centered in the cluster. The second estimate yields
$\mu_\tau(A\cap N^{-1}(J))\le C_A\sqrt\delta$.
Thus $(N_*(\mu_\tau|_A))|_K\le C_{A,K}\beta_K$ on dyadic intervals,
including the incompatible ones up to null endpoints. This
domination extends to Borel sets. Taking the countable cover by $A$
proves absolute continuity.
\end{proof}

\ProofPoint{even}{Theorem 2}
\begin{proof}[Proof of Theorem~\ref{t:even}]
Equation~\eqref{e:cyclic} gives the support and carrier of $\mu_\tau$.
Lemma~\ref{l:cover} gives the two set dimensions, and
Proposition~\ref{p:logs} gives local dimension zero at every
$E\in E_\tau$. By Lemma~\ref{l:free} and differentiation of measures,
at $\eta|_K$-almost every $s$ the ratios of $\eta|_K$ to $\beta_K$
and to $\eta$ on $I_\delta(s)$ have finite positive limits. Hence
$\eta(I_\delta(s))\asymp_s\sqrt\delta$ there as $\delta\downarrow0$. The countable cover
proves that $\eta$ is exact dimensional of dimension $1/2$.
\end{proof}

\section{The density of states and returning traces}\label{s:dos}

By Lemma~\ref{l:code} the trace signs are independent fair signs
under $\nu$. Discard the null set of dyadic $N$-values throughout
Sections~\ref{s:dos} and~\ref{s:zero}. The cylinders
of the first $n$ signs are the intersections of $\Sigma$ with the
components of $\R\setminus\{\gamma_n=0\}$. In the $N$ coordinate
they are dyadic intervals. Hence the dyadic density theorem applies.

\subsection{A bound for large traces}
\begin{lemma}[A uniform tail estimate]\label{l:tail}
Uniformly in $n$ and $u\ge1$,
$\nu\{\log(2+|t_n|)>u\}\le C/u$. In particular \eqref{e:slow}
holds $\nu$-almost everywhere.
\end{lemma}
\begin{proof}
As in Proposition~\ref{p:split}, $X_n=\log(2+|t_n|)$ satisfies
$X_n\le2X_{n-2}+C_0$. Choose $A$ so that $A-C_0$ exceeds $\log 5$
and the maxima of $X_0,X_1$ on $\Sigma$.
For $X_n>u\ge A$ and $q=\lfloor\log_2(u/A)\rfloor$, iteration
gives $X_{n-2j}>2^{-j}u-C_0\ge A-C_0$ for $0\le j\le q$.
All indices exist, since reaching 0 or 1 would give a contradiction.
For $i=n-2j$ with $0\le j<q$, both $|t_i|,|t_{i-2}|>3$, so
$t_i+2=t_{i-1}(t_{i-2}^2-2)$ forces $t_i,t_{i-1}$ to have the same
sign. These $q$ disjoint pairs give probability at most
$2^{-q}\le2A/u$. Apply Borel--Cantelli with $u=n(\log n)^2$.
\end{proof}

\subsection{A comparison inside one sign cylinder}
Set $x_n=t_n$ for $n\ge0$. For $n\ge1$ write
$y_n=t_{n-1}^2-2$ and $d_n=y_n-x_n=2\ell_n\gamma_n$. Thus
\begin{equation}\label{e:xy}
 x_{n+1}=x_n y_n-2,\qquad y_{n+1}=x_n^2-2,\qquad d_{n+1}=-x_n d_n.
\end{equation}

\begin{lemma}[Resolvent comparison]\label{l:resolvent}
On any component $I$ of $\R\setminus\{\gamma_n=0\}$ let
$u=1/\gamma_n$ and $R=x_nu+\ell_n$. For $E,E'\in I$,
\begin{equation}\label{e:resbound}
             2|u(E)-u(E')|\le |R(E)-R(E')|.
\end{equation}
If $|x_n(E)|\le M$ and $|\gamma_n(E)|\ge\varepsilon>0$, then
$|d_n(E')|\ge c(M,\varepsilon,\lambda)>0$ whenever $x_{n+1}(E')<0$.
\end{lemma}
\begin{proof}
Let $L=N_n-1$. For $G(z)=(z-J^{(n)})^{-1}$, cofactor expansion
and reflection give $G_{1L}=u$ and $G_{11}=G_{LL}=-b_n'/\gamma_n$ in the notation
of \eqref{e:prefix}. Thus $R=z-2G_{11}$. Since $G'=-G^2$ and
$(G^2)_{11}=(G^2)_{LL}$, $R'=1+2(G^2)_{11}\ge2|u'|$ on $I$.
Integration gives \eqref{e:resbound}. At $E$, $|u|+|R|$ is bounded.
At $E'$, $R^2=\lambda^2+u^2 x_n y_n\le\lambda^2+2u^2$.
Consequently $|u(E')|\le C+|u(E')|/\sqrt2$, which proves the
claim since $|d_n|=2|\lambda|/|u|$.
\end{proof}

We will use a simple consequence of \eqref{e:band}. If $x_jd_j<0$, then
\begin{equation}\label{e:opposite}
                   |x_j|\ge\min(1,|d_j|/3).
\end{equation}
Indeed, $|x_j|<1$ and $|x_j|\le |d_j|/3$ imply
$x_{j+1}\le-2-2x_j^2$ and
$x_{j+2}\ge(2+2x_j^2)(2-x_j^2)-2>2$, a contradiction.
In particular the inequality is strict when $|d_j|<3$.

\begin{proposition}[Boundedness on one parity]\label{p:oneparity}
For $\nu$-almost every $E$, boundedness of either parity of the
trace sequence is equivalent to $E\in B$ and to $\gamma_n\to0$.
\end{proposition}
\begin{proof}
Fix $r=0,1$ and an integer $M\ge2$. Let $B_{M,r}$ consist of
those energies in $\Sigma$ with $|t_{2k+r}|\le M$ for all $k\ge0$.
Suppose $E\in B_{M,r}$, $n\equiv r\bmod2$, $n\ge1$ and
$|\gamma_n(E)|\ge\varepsilon>0$. On the cylinder through $E$
of length $n$, the sign of $d_n$ is fixed. Prescribe the signs
\begin{equation}\label{e:pattern}
 x_nd_n<0,\quad x_{n+1},x_{n+2}<0,\quad
 x_{n+3},\ldots,x_{n+m+5}>0 .
\end{equation}
This has relative mass $2^{-m-6}$. There $|d_n|\ge c>0$ by
Lemma~\ref{l:resolvent}. By \eqref{e:xy} and \eqref{e:opposite},
the first three steps give $d_{n+3}\ge c'>0$ uniformly.
Three consecutive positive traces force the first to exceed
$\sqrt2$ by \eqref{e:rec}. Hence for odd $m$,
$d_{n+3+m}\le-c'(\sqrt2)^m$. Choose $m$ so that this is less
than $-M-2$. Since $y_{n+3+m}\ge-2$, we have $x_{n+3+m}>M$
at the prescribed parity.

At a density point of $B_{M,r}$ this fixed loss of relative mass
can occur only finitely often. Taking $\varepsilon=1/k$ gives
$\gamma_n\to0$ along parity $r$, and $\gamma_{n+1}=x_n\gamma_n$
gives the other parity. Take the union over $M,r$ and use
\eqref{e:equiv} for the converse.
\end{proof}

\subsection{Returns to a fixed pair of traces}
\begin{lemma}[Returns on both parities]\label{l:minus}
For $\nu$-almost every $E$ and each $r=0,1$, there are indices
$n\to\infty$, $n\equiv r\bmod2$, along which
$(t_n,t_{n+1},\gamma_n)\to(-1,-1,0)$.
\end{lemma}
\begin{proof}
For fixed $m$, the conditions $x_n d_n>0$ and
$x_{n+1},\ldots,x_{n+m}<0$ have probability $2^{-m-1}$ given
the first $n$ signs. The probability of $k$ consecutive failures
on disjoint trials is $(1-2^{-m-1})^k$. Thus runs of every length
occur arbitrarily late almost surely.

On the negative run, $d_j<0$ by \eqref{e:xy}. Write
$a=-x_j$, $b=-d_j$ and use primes for the next step in the run.
Then $a+b\le2$, $b'=ab$ and $a'=2-a^2-b'$.
Since $3\log a\le3(a-1)\le a-a'-b'$, the quantity $w=be^{a/3}$
satisfies
\[
 w'/w\le e^{-b'/3},\qquad
 1/w'-1/w\ge(1-e^{-b'/3})/w'\ge e^{-4/3}/3 .
\]
Thus $d_j\to0$ at indices of either parity in the middle of
increasingly long runs. By \eqref{e:xy} any limit of the
corresponding $x_j$ has all forward iterates under $x\mapsto x^2-2$
in $[-2,0]$. In the coordinate $x=2\cos(\pi\theta)$ the map is
$T(\theta)=1-|2\theta-1|$. On $[1/2,1]$ it doubles the distance
from $2/3$, so the only possible limit is $-1$.
\end{proof}

\section{Zero density of states for bounded orbits}\label{s:zero}

By Proposition~\ref{p:oneparity}, it remains to exclude
$\gamma_i\to0$ under $\nu$. At selected times a
quantity $V_i$ comparable to $1/|\gamma_i|$ has nearly centered
logarithmic increments. To exploit this fact we must use only
the known signs when choosing the scale of comparison.
A second logarithm makes the drift negative.

\subsection{A change of variables and a comparison orbit}\label{s:change}
Use $\epsilon_i=\sgn t_i$ for $i\ge0$. For $i\ge1$ put $p_i=d_i/3$
and $z_i=x_i+p_i$. Then
\begin{equation}\label{e:normal}
 p_{i+1}=-x_i p_i,\qquad z_{i+1}=z_i^2-2-p_i^2,\qquad
                     2+z_{i+1}=(z_i-p_i)(z_i+p_i).
\end{equation}
This choice cancels the linear error in the quadratic recursion.
Define $V_i$ when $|z_i|<2$ by
\begin{equation}\label{e:amp}
 V_i^2=1+\frac{4-z_i^2}{p_i^2}=\frac{2-z_{i+1}}{p_i^2},
 \qquad V_i>0 .
\end{equation}
If also $|z_{i+1}|<2$, substitution gives the exact increment
\begin{equation}\label{e:logstep}
 \begin{aligned}
 V_{i+1}^2&=1+V_i^2\frac{z_i+p_i}{z_i-p_i}=1+V_i^2e^{2\beta_i},\\
 \beta_i&=\epsilon_i\sgn(p_i)\,
   \arsinh\left(\frac1{V_i}\sqrt{\frac{2-z_{i+1}}{2+z_{i+1}}}\right),\\
 \Delta_i:=\log(V_{i+1}/V_i)&=\beta_i+\tfrac12\log(1+V_i^{-2}e^{-2\beta_i}).
 \end{aligned}
\end{equation}
Indeed $|z_i|>|p_i|$ and $\sgn z_i=\epsilon_i$. By \eqref{e:amp}
the unsigned argument is $|p_i|/\sqrt{z_i^2-p_i^2}$, so
$e^{\beta_i}=|z_i+p_i|/\sqrt{z_i^2-p_i^2}$.

Let $\theta_i$ have itinerary $\epsilon_i,\epsilon_{i+1},\ldots$
under the tent map $T$ of Lemma~\ref{l:minus}, assigning $+1$
to the left branch and $-1$ to the right. The inverse branches
contract by $1/2$, so $\theta_{i+1}=T\theta_i$. Each $\theta_i$
is uniform on $[0,1]$ by Lemma~\ref{l:code}. Omit ambiguous
itineraries, a null set, and set
\[
 q_i=2\cos(\pi\theta_i),\qquad Q_i=|q_i|=\sqrt{2+q_{i+1}} .
\]
Thus $Q_i$ depends only on signs strictly after $i$, while
$\sgn p_i$ depends only on signs strictly before $i$.

Fix $n_0\ge1$, $\varepsilon=10^{-3}$, and write
$\mathcal S=\{E\in\Sigma: |p_i|\le\varepsilon\ \text{for all }i\ge n_0\}$
with the preceding exclusions. We condition the sign law only
on finite prefixes. Membership in $\mathcal S$ is used solely
in deterministic estimates.

\begin{lemma}[Comparison of angles]\label{l:angle}
On $\mathcal S$, for $i\ge n_0$, we have $|x_i|\le2+3\varepsilon$,
$\sgn z_i=\epsilon_i$ and, with $\bar z_i$ the projection of $z_i$
onto $[-2,2]$,
\begin{equation}\label{e:angle}
 \alpha_i=\pi^{-1}\arccos(\bar z_i/2),\qquad
                 |\alpha_i-\theta_i|\le C|p_i|^{7/8}.
\end{equation}
\end{lemma}
\begin{proof}
If $|x_i|>2+3\varepsilon$, then $|x_i y_i|>4$, contradicting
\eqref{e:band} at $i,i+1$. The sign follows from \eqref{e:opposite}. Clipping gives
$|\bar z_i^2-2-\bar z_{i+1}|\le p_i^2$ since $|z_i|>2$
implies $z_{i+1}\ge2-p_i^2$. The inverse cosine is
$1/2$-H\"older, so $|T\alpha_i-\alpha_{i+1}|\le C|p_i|$.
Since $\alpha_i,\theta_i$ are on the same branch,
\[
 |\alpha_i-\theta_i|\le C\sum_{m\ge0}2^{-m}|p_{i+m}|
 \le C'|p_i|^{7/8}.
\]
Use $|p_{i+m}|\le\min(\varepsilon,(2+3\varepsilon)^m|p_i|)$
and $(2+3\varepsilon)^{7/8}<2$.
\end{proof}

\subsection{Comparison on a finite cylinder}\label{s:cylinder}
Call an index $j\ge n_0$ selected if $\epsilon_{j+1}=-1$. Then
$\theta_j\in[1/4,3/4]$ and, on $\mathcal S$, $|z_j|\le1.5$
by \eqref{e:normal}. Thus $V_j\asymp1/|p_j|$.
For the cylinder $\mathcal C_j$ of signs through $j+1$ put
\[
 U(\mathcal C_j)=\sup_{\mathcal C_j\cap\mathcal S}V_j,
                      \qquad\sup\varnothing=0.
\]

\begin{lemma}[Variation within a cylinder]\label{l:proxy}
If $U=U(\mathcal C_j)>0$, then $V_j\asymp U<\infty$
on $\mathcal C_j\cap\mathcal S$. Two points there agreeing
through sign $j+r-1$, $r\ge2$, satisfy
\[
 |\log V_j(E)-\log V_j(E')|\le C(U^{-7/8}+2^{-r}).
\]
For any later selected index $e$ on the same orbit in $\mathcal S$,
\begin{equation}\label{e:cheap}
                     \log V_e\le\log V_j+C(e-j).
\end{equation}
\end{lemma}
\begin{proof}
In Lemma~\ref{l:resolvent}, $R=z_j u+\ell_j/3$ with $u=1/\gamma_j$.
Thus
\[
 (2-|z_j(E)|)|u(E)-u(E')|\le |u(E')|\,|z_j(E)-z_j(E')|.
\]
As $|z_j|\le1.5$, interchanging the two points gives
comparability of $|u|$, hence of $V_j$. The angles $\theta_j$ differ by at
most $2^{-r}$, so \eqref{e:angle} bounds the difference of $z_j$
by $C(U^{-7/8}+2^{-r})$. Apply the same inequality and \eqref{e:amp}.

To prove \eqref{e:cheap}, mark the indices $i\in[j,e)$ with
$|x_i|<1/2$ and mark $e$. For consecutive marks $i<k$, replace
$x_i$ by zero keeping $p_i$ fixed. The new $(x,p)$ is $(-2,0)$
at $i+1$ and $(2,0)$ thereafter, so its first component at $k$
differs from $x_k$ by at least $0.4$. On a fixed rectangle containing
both paths the map is Lipschitz with constant $C_0>1$. Hence
$|x_i|\ge0.4 C_0^{-(k-i)}$. All unmarked factors have modulus at
least $1/2$. Multiplying yields $|p_e/p_j|\ge\exp(-C(e-j))$.
\end{proof}

\subsection{A centered sum over a block}\label{s:frozen}
Condition on a selected cylinder $\mathcal C_j$ with $U$ large
and denote this law by $\PP$. Put
\[
 L=\log U,\quad h=U^{-1},\quad b=\lceil L^{10}\rceil,\quad
 r=\lceil4\log_2 U\rceil,\quad \tau_0=h/L^4 .
\]
Here $h$ sets the scale of a typical increment. The block length
$b$ is large compared with the margins of length $r$, but
$bh^\delta\to0$ for every $\delta>0$.
Let $e$ be the first selected index at or after $j+b$.
Then $W=e-j-b$ satisfies $\PP(W\ge m)=2^{-m}$ for integers
$m\ge0$. We compare increments in the interior of the block,
leaving $r$ signs at either end for the dependence on the past
and the future. Use integer intervals
\[
 I=[j+r,j+b-r),\qquad J=[j,j+b+r].
\]
In each refinement through $j+r-1$ choose $h_0=1/V_j(E_0)$
at a point of $\mathcal S$ there, or take $h_0=h$ if there
is none. Thus $h_0\asymp h$ and $V_j^{-1}=h_0+O(h^{1+7/8})$
on $\mathcal S$ by Lemma~\ref{l:proxy}. Define
\begin{equation}\label{e:frozen}
 Z=\sum_{i\in I}f_i,\qquad
 f_i=\epsilon_i\sgn(p_i)\,
 \arsinh\left(h_0\frac{\sqrt{4-q_i^2}}{\max(Q_i,\tau_0)}\right).
\end{equation}
Flipping $\epsilon_i$ leaves $h_0$, $\sgn p_i$ and $Q_i$ unchanged.
Thus $\EE Z=0$ exactly.

Let $\mathcal D$ be the union of the events
\[
 W>r,\qquad \min_{i\in J}Q_i<\tau_0,\qquad
                 \#\{i\in J:Q_i<h^{2/3}\}\ge2 ,
\]
and put $\mathcal G_0=\mathcal D^c$.
\begin{lemma}[Exceptional blocks and jumps]\label{l:smallprob}
As $h\downarrow0$, uniformly in the starting cylinder,
\begin{equation}\label{e:bad}
 \PP(\mathcal D)=O(bh/L^4),\qquad
 \EE[\id_{\mathcal D}|Z|]=o(bh/L).
\end{equation}
On $\mathcal G_0$ one has $|Z|\le C\log L$, and
$\EE[\id_{\mathcal G_0}Z^2]\ge c b h$.
\end{lemma}
\begin{proof}
For $k>i\ge j$ and small $a>0$,
\begin{equation}\label{e:two}
 \PP(Q_i<a)\le Ca,\quad
 \PP(Q_i<a,Q_k<a)\le Ca^2,\quad
 \EE[\id_{\{Q_i\ge\tau_0\}}/Q_i]\le CL.
\end{equation}
Indeed only two signs from $j$ onwards have been fixed, costing
a factor at most four in the uniform angle law. For the pair
estimate, the interval $Q_i<a$ has length $O(a)$ about $1/2$.
Since $T^{k-i}(1/2)$ is an endpoint, a second visit requires
$2^{k-i}a\ge c$. Then the interval meets $O(2^{k-i}a)$ branches
of $T^{k-i}$, each contributing length at most $Ca2^{i-k}$.

The first and third events defining $\mathcal D$ have total
probability $O(h^4+b^2h^{4/3})$, and always $|Z|\le Cb\log L$.
Outside the third event, at most one term can exceed $Ch^{1/3}$
in modulus and that term is $O(\log L)$. Since the second event
has probability $O(b\tau_0)$, this proves \eqref{e:bad}.
For $i\in I$ the angle law is unchanged, so
$\PP(h\le Q_i\le2h)\asymp h$. Subtracting pair probabilities
and $\PP(\mathcal D)$ gives probability at least $cbh$ of such
a visit in $I$ on $\mathcal G_0$. Then one term has modulus
bounded below and the others sum in modulus to $O(bh^{1/3})$.
This gives the stated lower bound on the second moment.
\end{proof}

\subsection{Comparison with the actual increments}\label{s:increments}
Although $\mathcal G_0$ and $Z$ depend on signs beyond $e+1$,
the next estimate applies to every continuation in $\mathcal S$
of the terminal word.

\begin{lemma}[Uniform error on the terminal cylinder]\label{l:increments}
On $\mathcal G_0$ there exists $D\ge0$ with
$\EE[\id_{\mathcal G_0}D]=o(bh/L)$ such that
\begin{equation}\label{e:blockerror}
 \left|\log\frac{V_e(\widetilde E)}{V_j(\widetilde E)}-Z\right|\le D
        \qquad(\widetilde E\in\mathcal C_e\cap\mathcal S).
\end{equation}
\end{lemma}
\begin{proof}
Fix a sample in $\mathcal G_0$. Use $\theta_i,q_i,Q_i$ for
this sample and tildes for the corresponding quantities at
$\widetilde E$. Evaluate $x_i,p_i,z_i,\alpha_i,V_i$ at $\widetilde E$.

\emph{One step.} For $j\le i<e$,
\begin{equation}\label{e:continuation}
 |\widetilde\theta_i-\theta_i|\le2^{i-e},\qquad
                        \widetilde Q_i\asymp Q_i .
\end{equation}
Indeed both terminal angles lie in $[1/4,3/4]$. The two preimages
are in the middle half of the same branch interval of $T^{e-i}$,
whose interior excludes $1/2$. Thus their distances from $1/2$
are comparable.

While $V_i\ge 1/(hL^5)$, \eqref{e:amp} gives $|p_i|\le s:=3hL^5$.
By \eqref{e:angle}, $|x_i|\le C(Q_i+s^{7/8})$. Applying that lemma
again with $p_{i+1}=-x_ip_i$ gives
\[
 |\alpha_{i+1}-\widetilde\theta_{i+1}|
 \le C\big[s(Q_i+s^{7/8})\big]^{7/8}
 \le Ch^{1/2}Q_i.
\]
The last bound follows by dividing by $Q_i\ge h/L^4$ and using
$2(7/8)-1>1/2$ and $7/8+(7/8)^2-1>1/2$.
Since $\sqrt{2+\widetilde q_{i+1}}=\widetilde Q_i$, the half-angle
formula gives $\sqrt{2+\bar z_{i+1}}=\widetilde Q_i(1+O(h^{1/2}))$.
Thus $z_{i+1}>-2$, and $z_{i+1}<2$ follows from \eqref{e:normal}.
For $i\in I$, $2^{i+1-e}\le 2^{-r}\le h^4$, so
\[
 \sqrt{2+z_{i+1}}=Q_i(1+O(h^{1/2})),\qquad
 \sqrt{2-z_{i+1}}=\sqrt{4-q_i^2}+O(h^{1/2}).
\]
Both follow from the Lipschitz half-angle functions.
In \eqref{e:logstep} we have $e^{|\beta_i|}\le C(1+hL^5/Q_i)\le CL^9$,
so $\Delta_i=\beta_i+O(h^{3/2})$.

\emph{Control of the scale.}
There is at most one $a\in[j,e)$ with $Q_a<h^{2/3}$.
Until a first crossing below $1/(hL^5)$, the other steps
contribute at most $Cb h^{1/3}L^5=O(h^{1/4})$ in total absolute
increment. Since $V_j\asymp1/h$, we still have $V_a\asymp1/h$
at the exceptional step, if present. Hence
$e^{|\Delta_a|}\le C(1+h/Q_a)\le CL^4$.
Thus $V_i\ge c/(hL^4)$ up to and including a putative first
crossing. This rules it out for large $L$.

\emph{Summing the errors.}
From $|e^{\pm\arsinh t}-1|\le2t$ for $t\ge0$ and \eqref{e:logstep},
\[
 |\Delta_i|\le ChL^5/Q_i,\qquad
 |V_{i+1}^{-1}-V_i^{-1}|\le Ch^2 L^{10}/Q_i .
\]
For the second inequality use
$V_{i+1}^{-1}=V_i^{-1}e^{-\beta_i}(1+O(h^{3/2}))$ and
$V_i^{-1}\le hL^5$. For $i\in I$ we compare with \eqref{e:frozen}.
Every continuation shares the same $h_0$ since $j+r-1<e$.
The initial error is $|V_j^{-1}-h_0|=O(h^{1+7/8})$.
First replace $V_i^{-1}$ by $h_0$ in $\beta_i$, telescoping
the second inequality above. Then the half-angle errors are
multiplied by $h_0=O(h)$. Since $\arsinh$ is $1$-Lipschitz, this gives
\[
 |\Delta_i-f_i|\le C\left(\frac{h^{3/2}}{Q_i}
       +h^2 L^{10}\sum_{m=j}^{i-1}\frac1{Q_m Q_i}\right).
\]
For $m<i$ at least one of $Q_m,Q_i$ is at least $h^{2/3}$.
Thus $(Q_mQ_i)^{-1}\le h^{-2/3}(Q_m^{-1}+Q_i^{-1})$.
Adding the margins with the first inequality above, we may take
\begin{equation}\label{e:errorbound}
 D=C\left(bh^{4/3}L^{10}\sum_{i\in J}Q_i^{-1}
             +hL^5\sum_{i\in J\setminus I}Q_i^{-1}\right).
\end{equation}
This bound is independent of the continuation. By \eqref{e:two} its
integral on $\mathcal G_0$ is at most
$C(b^2 h^{4/3}L^{11}+rhL^6)=o(bh/L)$, since $b\asymp L^{10}$ and
$r=O(L)$.
\end{proof}

\subsection{A nonnegative supermartingale}\label{s:mart}
\begin{proposition}[Nonconvergence to zero]\label{p:nondecay}
For every $\lambda\ne0$, $\nu\{E:\gamma_n(E)\to0\}=0$.
\end{proposition}
\begin{proof}
On a selected cylinder let $Y=\log\log U$ if it meets $\mathcal S$,
and $Y=0$ otherwise. Then $Y\ge0$ by \eqref{e:amp} and
$|z_j|\le1.5$ at selected times in $\mathcal S$.
Write $Y'$ for the value on the next cylinder $\mathcal C_e$.

On $\mathcal G_0$, if $\mathcal C_e$ meets $\mathcal S$, taking
the supremum in \eqref{e:blockerror} gives
$\log U(\mathcal C_e)\le L+Z+D$. As $|Z|\le C\log L$, for large $L$
\[
 Y'-Y\le \log(1+Z/L)+\frac{D}{L+Z}
          \le\frac{Z+2D}{L}-\frac{Z^2}{4L^2}.
\]
The same upper bound holds if $\mathcal C_e$ misses $\mathcal S$,
since then $Y'-Y=-\log L$. The integral of $Z$ on $\mathcal G_0$
is $o(bh/L)$ by centering and \eqref{e:bad}. Thus
Lemmas~\ref{l:smallprob} and~\ref{l:increments} give a contribution
at most $-cbh/L^2$ from $\mathcal G_0$.

On $\mathcal D$, \eqref{e:cheap} bounds the positive part of the
increment by $\log(1+C(b+W)/L)\le C'(\log L+W)$.
Use $W\le r$ and \eqref{e:bad}, then the geometric tail for $W>r$.
The resulting integral is $O(rbh/L^4+r2^{-r})=o(bh/L^2)$.
Consequently for all sufficiently large $U$,
\begin{equation}\label{e:drift}
                         \EE(Y'-Y)\le-c'bh/L^2 .
\end{equation}

Start on any selected cylinder above this threshold and iterate
until $U$ falls below it, then keep $Y$ constant. Each terminal
cylinder is determined by its finite prefix, so the unused signs
remain independent and fair. Thus $Y$ is a nonnegative supermartingale.
In particular, if we also stop at the first $Y\ge A$, the expectation
after any number of steps is at most the starting value $Y_0$.
The probability of ever reaching $A$ is at most $Y_0/A$.
Letting $A\to\infty$ excludes divergence to infinity.

There are almost surely infinitely many selected indices. If
$p_i\to0$, then the energy lies in $\mathcal S$ for some $n_0$
and $V_j\to\infty$ at the selected indices. From any sufficiently
late starting cylinder, $U(\mathcal C_j)\ge V_j$ would force
$Y\to\infty$ without stopping. Taking the countable union over
$n_0$ and starting cylinders excludes this event up to a null set.
Since $\lambda\ne0$, the assertion follows.
\end{proof}

\subsection{From the density of states to the spectral projections}\label{s:projdos}
\ProofPoint{dos}{Theorem 3}
\begin{proof}[Proof of Theorem~\ref{t:dos}]
Propositions~\ref{p:oneparity} and~\ref{p:nondecay} give $\nu(B)=0$
and unboundedness of both parities almost surely. On each $E_\tau$
one parity has absolute values tending to $\sqrt2$ by
Proposition~\ref{p:split}. Hence $\nu(\rr)=1$ and
Lemma~\ref{l:tail} gives $\nu(\rr_{\mathrm s})=1$.

Let $A\subset\rr_{\mathrm s}$ consist of energies satisfying both
return conditions of Lemma~\ref{l:minus}. Then $\nu(A)=1$.
By \eqref{e:dos}, $m_\xi(A)=1$ for $\rho$-almost every phase.
Joint cyclicity yields $\id_A(H_\xi)=I$ on the same full-measure
set of phases, simultaneously for every vector.
\end{proof}

\section{Spectral projections for individual phases}\label{s:proj}
At a reflection center the two projections are determined by the
cyclic measures. For every other phase we use the four-block
contraction of Lemma~\ref{l:four}.

\subsection{The two escape projections}
\ProofPoint{phase}{Theorem 4}
\begin{proof}[Proof of Theorem~\ref{t:phase}]
\emph{(i) A phase with a center.}
Translate the center to zero. By \eqref{e:cyclic} and cyclicity in the
two reducing subspaces, the ranges of $\id_B(H_\tau)$ and
$\id_{E_\tau}(H_\tau)$ contain, respectively, the odd and even
subspaces. The ranges are orthogonal and the two subspaces span $\ell^2(\Z)$,
so both inclusions are equalities. Taking squared norms gives \eqref{e:mass}.

\smallskip
\emph{(ii) A phase without a center.}
Part (i) settles \eqref{e:projection} at both kinds of center.
By Lemma~\ref{l:holes} it remains to consider
$\bigcap_n C_n=\varnothing$.
For $\ell_q=\tau$ let
\[
 K_q=\bigcap_{k\ge0}
  \{E\in\Sigma:|t_{q+2k}(E)|\ge4/3,\ |t_{q+2k+1}(E)|\ge12\}.
\]
These compact sets cover $E_\tau$ by \eqref{e:sign}. Put
$\Pi=\id_{K_q}(H_\xi)$ and $Y_s=\Pi\delta_s$. Since
$Y_{s+1}+Y_{s-1}=(H_\xi-V_\xi(s))Y_s$, the polynomial identities
\eqref{e:four} hold for $Y$ with $H_\xi$ in place of $E$. On $\ran\Pi$
the spectral theorem bounds the two inverse norms by $3/4$ and $1/12$.
Thus \eqref{e:contr} holds with absolute values replaced by norms.

Let $Z=\sup_{s\in C_q}\|Y_s\|\le1$. Each $s\in C_q$ has a last level
$n$ among $q,q+2,\ldots$ with $s\in C_n$. It is one of the three
interior sites of a block with endpoints in $C_{n+2}\subset C_q$.
Hence $\|Y_s\|\le7Z/8$ for every such $s$, so $Z=0$.
No trace zero belongs to $K_q$, since the traces would
eventually equal two. By \eqref{e:prod}, $\gamma_q$ has no zero
there either. For $s\in C_q$ the endpoint formula now gives
\[
 0=Y_{s+N_q}=\gamma_q(H_\xi)Y_{s+1}+b_q'(H_\xi)Y_s,
\]
so $Y_{s+1}=0$. Joint cyclicity gives $\Pi=0$. Taking the countable
union proves \eqref{e:projection}. Excluding both escape sets leaves
$B\cup\rr$ by Proposition~\ref{p:split}.
\end{proof}

\subsection{Consequences for centered phases}
Every centered phase and its translates have maximal spectral type
singular to $\nu$ and to $m_\xi$ for $\rho$-almost every $\xi$, by
\eqref{e:mass} and Theorem~\ref{t:dos}. Conversely, integrating
\eqref{e:projection} gives another proof that $\nu(E_\tau)=0$,
since $\mathcal O_\tau$ is countable and $\rho$ is nonatomic.

\begin{consequence}[Noncentral site measures]\label{c:site}
For $\tau=\pm\lambda$ and $j\ne0$, let
$\omega=\mu_{\delta_j}^{(\tau)}$. Then
$\omega(B)=\omega(E_\tau)=1/2$ and
\[
 d_\omega(E)=
 \begin{cases}
 1 & \text{for }\omega\text{-almost every }E\in B,\\
 0 & \text{for }\omega\text{-almost every }E\in E_\tau .
 \end{cases}
\]
\end{consequence}
\begin{proof}
We use a consequence of differentiation of measures here and in
Section~\ref{s:typ}. If $\omega_1\ll\omega_2$ are finite, then at
$\omega_1$-almost every point the ratio of their interval masses
tends to a finite positive limit. Both local dimensions agree there.

Now $(\delta_j\pm\delta_{-j})/2$ have squared norm $1/2$.
By \eqref{e:mass} their spectral measures are $\omega|_{E_\tau}$
and $\omega|_B$, respectively. Cyclicity gives
$\omega|_{E_\tau}\ll\mu_\tau$ and $\omega|_B\ll\nu_D$.
Comparing each restriction with $\omega$ and its cyclic measure,
Theorems~\ref{t:even} and~\ref{t:odd} give the asserted dimensions.
\end{proof}

\subsection{Subordinacy and frequencies on the escape sets}
\begin{consequence}[Subordinacy on the escape sets]\label{c:converse}
At every $E\in E_\tau$, the solution $u_\tau$ is bounded and
subordinate on the right half-line.
\end{consequence}
\begin{proof}
Fix a large $q$ with $\ell_q=\tau$ so that \eqref{e:contr} applies
at every level $q+2k$. The values $u_\tau(0)=1$ and
$u_\tau(N_{q+2k})=t_{q+2k}/2$ have modulus at most one.
Successive subdivisions give the same bound at all nonnegative
multiples of $N_q$. Since $\gamma_q\ne0$, the endpoint formula
determines the intervening values with a fixed bound.
On the other hand, \eqref{e:expsmall} and \eqref{e:growth} give
$|u_D(N_j)|=|\gamma_j|\ge\exp(c_E\sqrt{N_j})$ for all large $j$,
after reducing $c_E$. For $N_j\le L<2N_j$, this gives an exponential
lower bound in $\sqrt L$ on the truncated norm of any independent
solution, whereas the norm of $u_\tau$ is $O_E(\sqrt L)$.
\end{proof}

\begin{proposition}[Frequencies of finite sign words]\label{p:freq}
For $\tau=\pm\lambda$, let $E_\tau^*$ consist of energies in
$E_\tau$ for which every word of length $m$ in $\{+1,-1\}$
has frequency $2^{-m}$ in $(\sgn t_{2k+r_\tau+1})_{k\ge0}$,
simultaneously for all $m\ge1$. Then $\mu_\tau(E_\tau^*)=1$ and
\[
 \id_{E_\tau^*}(H_\xi)=\id_{E_\tau}(H_\xi)\qquad(\xi\in\Om).
\]
\end{proposition}
\begin{proof}
On a set $K$ of Lemma~\ref{l:free}, put $n=2k+r_\tau$. Then
\[
               \sgn t_{n+1}=(-1)^{b_{n+1}+b_{n+2}}
\]
by \eqref{e:bits}, outside a null set of dyadic values.
After the prefix, $b_{n+2}$ is fixed and the $b_{n+1}$ are
independent fair bits under $\beta_K$. The sign sequence is thus
a fair Bernoulli sequence under this reference measure, up to a
finite prefix. The ergodic theorem applied to the countably many
cylinders gives the claimed frequencies. Lemma~\ref{l:free} transfers
these limits to $N_*\mu_\tau$ by absolute continuity on each $K$.
No independence under $\mu_\tau$ is required. The projection identity
follows from even cyclicity and translation on $\mathcal O_\tau$,
and from \eqref{e:projection} off this orbit.
\end{proof}

\subsection{A uniform estimate on bounded orbits}
Theorem~\ref{t:phase}(ii) leaves open how much mass an arbitrary
phase without a center assigns to $B$. The next estimate rules out
mass on any subset of $B$ of Hausdorff dimension zero.
Recall that $B_M=\{E\in\Sigma:\sup_n |t_n(E)|\le M\}$.

\begin{proposition}[Uniform local bounds on $B_M$]\label{p:bounded}
For each $M\ge2$ there are $\alpha_M>0$ and $C_M<\infty$ such that
\[
 \sup_{\xi,p}\mu_{\xi,\delta_p}(I_h(E))\le C_M h^{\alpha_M}
             \qquad(E\in B_M,\ 0<h<1).
\]
In particular every Borel subset of $B$ of Hausdorff dimension zero
has zero spectral projection for all phases.
\end{proposition}
\begin{proof}
Write $L=N_n$, take $s\in C_n$, and abbreviate
$V_j=V_\xi(s+jL)$, $y_j=u(s+jL)$, $x_j=t_n+(\ell_n-V_j)\gamma_n$.
By \eqref{e:dec}, $y_{j+1}+y_{j-1}=x_jy_j$. The coefficients $x_j$
are bounded uniformly by \eqref{e:prod}.

Fix $0\le i<L$ and put $z_j=u(s+jL+i)$. We first show that for
some scalar $a$ independent of $j$,
\begin{equation}\label{e:offset}
 z_{j+1}+z_{j-1}-x_j z_j=a(V_j-V_{j+1})y_{j+1}.
\end{equation}
Indeed, put $Y_j=(u(s+jL+1),y_j)^\T$ and
$B_j=(I+(\ell_n-V_j)U_{12})A_n$. Then $Y_j=B_jY_{j-1}$,
$\tr B_j=x_j$ and $B_j^{-1}=x_jI-B_j$. Thus
\[
 Y_{j+1}+Y_{j-1}-x_jY_j
      =(B_{j+1}-B_j)Y_j=(V_j-V_{j+1})(y_{j+1},0)^\T.
\]
The common interior word gives $z_j=(a,b)Y_j$ with $(a,b)$ the
second row of $P_i$, proving \eqref{e:offset} even when $\gamma_n=0$.

Choose $l\in\{3,4,5,6\}$ with $s+lL\in C_{n+1}\setminus C_{n+2}$.
Then $V_l=-\ell_n$ and $V_{l\pm1}=\ell_n$. With
$Z=\max_{1\le j\le8}|z_j|$, \eqref{e:offset} at $l-1,l$ gives
$|ay_l|+|ay_{l+1}|\le C_M Z$, since $2|\lambda|>0$ is fixed.
The recurrence for $ay_j$ gives $|ay_2|\le C'_M Z$ in at most four
backward steps. Applying \eqref{e:offset} at $j=1$ gives
$|z_0|\le C''_M Z$.

Every site has the form $s+i$. Squaring and summing over $L$
consecutive starting sites gives
\[
 \sum_{j=p}^{p+L-1}|u(j)|^2
       \le C_M\sum_{j=p+L}^{p+9L-1}|u(j)|^2 .
\]
The squared norm therefore grows by a factor at least $1+1/C_M$
when $L$ is replaced by $16L$. Iterating from $L=1$ and using
monotonicity gives $D_L=c_M L^{\delta_M}$ in Lemma~\ref{l:mass},
where $\delta_M=\log(1+1/C_M)/\log16$. By \eqref{e:alllengths}
we may take $L$ a small constant times $h^{-1/(1+p_M)}$, rounded
down, giving $\alpha_M=\delta_M/(1+p_M)$ for small $h$.
Enlarge the constant for the remaining radii. The covering argument in Corollary~\ref{c:full} now excludes
mass on any set of Hausdorff dimension zero in $B_M$. Take the
union over integer $M$ and use joint cyclicity.
\end{proof}

\section{Almost sure and Baire generic phases}\label{s:typ}
The two assertions of Theorem~\ref{t:typ} use different features of
translation. For part (i) we exploit the near repetition of
the potential under shifts by $2^n$. For part (ii) we move the
reflection center far from a given finite set of sites.

\subsection{A restriction on covariant matrices}\label{s:fixed}
For a solution at energy $E$, let $P_j^\xi(E)$ take
$(u(1),u(0))^\T$ to $(u(j+1),u(j))^\T$.
The following lemma will be applied to the density of a matrix
of spectral measures at a fixed energy.

\begin{lemma}[Covariance at a fixed energy]\label{l:covariance}
Fix $E\in\Sigma$ with $t_n(E)\ne0$ for every $n$.
Suppose $D(\xi,E)$ is a measurable real positive semidefinite
$2\times2$ matrix of rank at most one with integrable trace, and
for $\rho$-almost every $\xi$,
\begin{equation}\label{e:cov}
 D(S^j\xi,E)=P_j^\xi(E)D(\xi,E)P_j^\xi(E)^\T
                      \qquad(j\ge1).
\end{equation}
Then $D(\xi,E)=0$ almost surely.
\end{lemma}
\begin{proof}
Otherwise the rank is one almost surely by ergodicity and
invertibility. Write $D=vv^\T$, choosing $v$ measurably, for instance
by normalizing a nonzero column by the square root of the corresponding
diagonal entry. Then $v\in L^2(\rho)$ and
$P_j^\xi v(\xi)=\pm v(S^j\xi)$.

Put $L=2^n$. Shifting by $L$ or $2L$ can change letters only on
$C_n$, which contains any prescribed site with probability $1/L$.
Approximating $v$ in $L^2$ by functions of finitely many coordinates
and using invariance gives
\begin{equation}\label{e:rigid}
 v(S^L\xi)-v(\xi)\to0,\qquad v(S^{2L}\xi)-v(\xi)\to0
                        \quad\text{in probability}.
\end{equation}
With probability $1/8$ the unique point of $C_n$ in $[1,L]$ lies in
$C_{n+2}\setminus C_{n+3}$ by Lemma~\ref{l:holes}. The next point
lies in $C_n\setminus C_{n+1}$. Both carry $\ell_n$, so the two
successive words on $[1,2L]$ are identical cyclic rotations of $W_n$.
Hence $P_{2L}^\xi=(P_L^\xi)^2$ and $\tr P_L^\xi=t_n$. Applying
Cayley--Hamilton to $v(\xi)$ gives, for some signs,
\[
 \varepsilon_1 t_n v(S^L\xi)=\varepsilon_2 v(S^{2L}\xi)+v(\xi).
\]
Choose $a>0$ with $\rho\{\|v\|<a\}<1/16$. By \eqref{e:rigid} and
invariance, for each large $n$ one can choose a phase in the
repetition event with $\|v(S^L\xi)\|\ge a$ and both errors in
\eqref{e:rigid} tending to zero. Subtracting
$(1+\varepsilon_2)v(S^L\xi)$ shows that
$\dist(t_n,\{-2,0,2\})\to0$. This contradicts Lemma~\ref{l:three}.
\end{proof}

\subsection{A common carrier for a residual set}\label{s:generic}
For $U\subset\Om\times\Sigma$ write $U(\xi)=\{E:(\xi,E)\in U\}$.
The next lemma upgrades a projection containing one parity
subspace on a centered orbit to a full projection on a residual set.

\begin{lemma}[A projection on a residual set]\label{l:baire}
Let $U$ be a $G_\delta$ subset of $\Om\times\Sigma$. Suppose that
for some fixed $\tau$ and every $\xi\in\mathcal O_\tau$ the projection
$\id_{U(\xi)}(H_\xi)$ contains the even subspace about its center,
or that these projections all contain the odd subspace. Then
$\id_{U(\xi)}(H_\xi)=I$ on a dense $G_\delta$ set of phases.
\end{lemma}
\begin{proof}
Write $U=\bigcap_j U_j$ with $U_j$ open and decreasing.
For every nonzero finitely supported $f$, the sets
\[
       \{\xi:\mu_{\xi,f}(U_j(\xi))>\|f\|^2/3\}
\]
are open by weak continuity of $\delta_\xi\otimes\mu_{\xi,f}$,
which follows by polynomial approximation in \eqref{e:H}.
They are dense since shifts with center far from the support of
$f$ are dense by minimality. At such shifts $f$ and its reflection
have disjoint supports, so each parity component carries half the
squared norm.

Intersect over $j$ and a countable dense family of these vectors.
On the resulting dense $G_\delta$, continuity from above and
approximation in $f$ give $\id_{U(\xi)}(H_\xi)\ge I/3$. This
projection must be $I$.
\end{proof}

\subsection{Singularity and common carriers}
\ProofPoint{typ}{Theorem 5}
\begin{proof}[Proof of Theorem~\ref{t:typ}]
\emph{(i) A fixed comparison measure.}
Let $\mathsf M_\xi$ be the matrix of spectral measures for
$(\delta_1,\delta_0)$, of trace $2m_\xi$. Write $D(\xi,E)$ for the
density of its absolutely continuous part relative to $\sigma$.
Differentiation on shrinking intervals gives a jointly measurable
version, real symmetric and positive semidefinite, with
$\iint\tr D\dd\rho\dd\sigma\le2$.

All the spectral measures are singular with respect to Lebesgue
measure. The singular spectrum of a whole-line Jacobi operator has
multiplicity one \cite[Lemma~3.6]{Teschl}. Thus
$\dd\mathsf M_\xi/\dd(2m_\xi)$ has rank one almost everywhere
for $m_\xi$, being the outer product of the two coordinate functions
in a scalar spectral representation. Consequently $D$ has rank at
most one $\sigma$-almost everywhere.

The site recurrence and shift covariance give, as matrix measures,
\[
 \dd\mathsf M_{S^j\xi}(E)=P_j^\xi(E)\,\dd\mathsf M_\xi(E)\,
                       P_j^\xi(E)^\T .
\]
Taking densities yields \eqref{e:cov}. The countably many trace
zeros have zero $m_\xi$-mass for every $\xi$, hence the density
vanishes there $\sigma$-almost everywhere. Fubini and
Lemma~\ref{l:covariance} at $\sigma$-almost every remaining
$E\in\Sigma$ give $D=0$ almost everywhere for $\rho\times\sigma$.
Thus $m_\xi\perp\sigma$ for $\rho$-almost every $\xi$.
Take $\sigma=\nu$ for the first consequence and integrate the case
$\sigma=m_\eta$ over $\eta$ for the second. Mutual singularity is
measurable by testing separation against a countable dense family of
continuous $[0,1]$-valued functions on a common compact spectral interval.

\smallskip
\emph{(ii) A common carrier on a residual set.}
Recall $U_n$ from \eqref{e:fast}.
For $\tau=\pm\lambda$ put
\[
 G_\tau=\left\{E\in\Sigma:\limsup_{K\to\infty}
       \frac1K\sum_{k=1}^K\id_{U_{2k+r_\tau}}(E)=1\right\}.
\]
The averages are lower semicontinuous, so $G_\tau$ is $G_\delta$.
By \eqref{e:expsmall}, $E_\tau\subset G_\tau$.
In the intersection, both parities are unbounded and each has a
bounded subsequence. Hence $G_\lambda\cap G_{-\lambda}=\rr_{\mathrm f}$
by Proposition~\ref{p:split}. This intersection lies in
$\limsup_n U_n$, of Hausdorff dimension zero by Lemma~\ref{l:cover}
and $\sum_n 2N_n(2e^{-a_n})^s<\infty$ for every $s>0$.

By regularity choose $G_\delta$ sets $E_\tau\subset A_\tau\subset G_\tau$
with $\sigma(A_\tau\setminus E_\tau)=0$.
Then $F=A_\lambda\cap A_{-\lambda}$ is $\sigma$-null by disjointness
of the escape sets, and $\nu$-null since
$\rr_{\mathrm f}\cap\rr_{\mathrm s}=\varnothing$.
Apply Lemma~\ref{l:baire} to both $\Om\times A_\tau$, using
Theorem~\ref{t:phase}(i) on the even subspaces. The intersection
of the resulting residual sets gives full projection onto $F$.

For rational $0<\alpha<1$ and integers $k\ge1$ put
\[
 U_{\alpha,k}=\{(\xi,E):m_\xi([E-h,E+h])<h^\alpha
                        \text{ for some }0<h<1/k\}.
\]
These sets are open by weak continuity and upper semicontinuity
for closed intervals with moving centers (enlarge the limiting
interval by $\delta$, then let $\delta\downarrow0$).
Every section contains $\cA$ by \eqref{e:upperone}, applied to
$I_{2h}(E)$ with exponent greater than $\alpha$.
As $\nu_D(\cA)=1$, the projection on each centered orbit contains
the odd subspace by cyclicity. Apply Lemma~\ref{l:baire} to
$\bigcap_{\alpha,k}U_{\alpha,k}$ and intersect with the preceding
residual set to obtain $\mathcal G$.

For $\xi\in\mathcal G$ we have $\overline d_{m_\xi}\ge1$
$m_\xi$-almost everywhere. The reverse bound holds almost everywhere
for any finite measure on the line, as in Theorem~\ref{t:odd}.
Also $\underline d_{m_\xi}=0$ almost everywhere, since a positive
lower local dimension on a positive-mass subset of $F$ would imply
$\Dimo F>0$ by the covering argument of Corollary~\ref{c:full}.
Differentiation transfers both conclusions to every nonzero spectral
measure, which is absolutely continuous with respect to $m_\xi$.
Finally $m_\xi(F)=1$ on $\mathcal G$ and $\int m_\xi(F)\dd\rho=0$
by \eqref{e:dos}, so $\rho(\mathcal G)=0$.
\end{proof}

\end{document}